\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=24mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,tabularx}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Minimum representation dimension]{Minimum Representation Dimension of Simplicial Complexes and Relation Spaces}
\author{Fangkai Cai}
\begin{document}
\begin{abstract}
We represent a finite simplicial complex by a family of subspaces and a fixed nonzero vector. For a complex other than a full simplex, we express the least possible ambient dimension as the minimum rank of a matrix subject to explicit linear constraints. Over every field and in every dimension at least two, we construct a space of row relations that cannot all hold at once, although those in any proper subspace can.
\end{abstract}
\maketitle

\section{Introduction}
Let $D$ be a finite set, and suppose that $\Delta\subseteq 2^D$ is closed under taking subsets and contains the empty set. For a field $k$, define
\[
 \mu_k(\Delta)=\min\{\dim_k G:\ 0\ne t\in G,\ N_i\le G,\
 (\forall S\subseteq D)\ (S\in\Delta\iff t\notin\textstyle\sum_{i\in S}N_i)\}.
\]
Taking one coordinate per facet gives a finite representation. Let $\mathcal F$ be the family of facets (faces maximal under inclusion) and $\mathcal B_\Delta$ the family of minimal nonfaces (nonfaces all of whose proper subsets are faces). The full simplex has minimum representation dimension one. If $\mathcal B_\Delta\ne\varnothing$, let $(P_i)_{i\in D}$ be a family of matrices $P_i\in k^{\mathcal F\times\mathcal B_\Delta}$ satisfying
\[
 \sum_i P_i=\mathbf1\mathbf1^{\mathsf T},\qquad
 P_i(F,B)=0\quad\text{if }i\notin B\setminus F .
\]
The two all-ones vectors in the outer product are indexed by $\mathcal F$ and $\mathcal B_\Delta$, respectively.
Theorem~\ref{res1-20.1} and Theorem~\ref{res1-21.1} reduce the dimension problem to the common left kernel of these matrices. Call $H\le k^{\mathcal F}$ feasible if there is such a family of matrices satisfying $H\subseteq\bigcap_i\ker P_i^{\mathsf T}$. Under the assumption $\mathcal B_\Delta\ne\varnothing$, we have
\[
 \mu_k(\Delta)=|\mathcal F|-\max_{H\text{ feasible}}\dim H.
\]
Under the same assumption, if $\Delta$ is a flag complex, meaning that every singleton is a face and every set whose pairs are edges is a face, then $H$ is feasible if and only if every line in $H$ is feasible. For general simplicial complexes, over every field and for every $d\ge2$, there is an infeasible space of dimension $d$ all of whose proper subspaces are feasible (Theorem~\ref{res1-21.6}).

Choose a basis of each $N_i$ and label its vectors by $i$. The resulting monotone span program accepts $S$ exactly when $t\in\sum_{i\in S}N_i$, that is, when $S$ is a nonface. G\'al's rectangle characterization uses all false inputs $S$ as rows and all true inputs $T$ as columns~\cite[Lemma~3.3 and Theorem~3.4]{Gal}. The entries sum to one at each position, and block $i$ is supported on $i\in T\setminus S$.

Choose a facet $F(S)\supseteq S$ and a minimal nonface $B(T)\subseteq T$. A table on facets and minimal nonfaces extends to the full table by copying entry $P_i(F(S),B(T))$, since
$$
B(T)\setminus F(S)\subseteq T\setminus S .
$$
Copying rows and columns preserves each block rank and the rank of the horizontal concatenation. Restriction cannot increase either rank, so both minima are unchanged.
For $\mathcal B_\Delta\ne\varnothing$, enumerate the indices as $1,\ldots,n$. Then
\[
 \text{minimum program size}=\min\sum_i\operatorname{rank}P_i,\qquad
 \mu_k(\Delta)=\min\operatorname{rank}[P_1\ \cdots\ P_n].
\]
For $n\ge3$ isolated vertices, take $n$ distinct lines in a plane over an infinite field and choose a separate target line. Any two input lines span the whole plane, but no single input line contains the target. No representation is possible in dimension one, and each index must contribute at least one input vector to the span program. Thus the two minima are $n$ and $2$, respectively.

The kernel diagram connects the representation problem with \v{C}ech cohomology. Use $G\to G/kt$ as the fixed observation map. Keep this map and the observations indexed by $W\subseteq D$. For the kernel sheaf and cover defined in Section~\ref{s:18.1}, the resulting degree-$q$ \v{C}ech cohomology is isomorphic to $\widetilde H^{q-1}(\Delta|_W;k)$, where $\Delta|_W=\{T\in\Delta:T\subseteq W\}$ is the induced subcomplex. Theorem~\ref{res1-18.2} realizes both these isomorphisms and their restriction maps at the cochain level. The quotient diagram gives a multigraded module by the constructions in~\cite[Sections~3 and~8]{GIII}. For the target vector construction this module is the Stanley--Reisner ring, and the cohomology formula recovers Hochster's formula.

\paragraph{Use of AI}
The author used OpenAI's Codex to translate the manuscript into English,
review the mathematical arguments, revise the exposition, check references
and prepare the accompanying verification script.

\section{The target vector and induced subcomplexes}\label{s:18.1}

Let $G$ be a finite-dimensional vector space over $k$, with $0\ne t\in G$ and $N_i\le G$. Index the subspaces $N_i$ by the finite set $D$ and choose a total order on $D$. Adjoin a new index $*$ with $N_*=kt$ and put it last. For $T\subseteq W\subseteq D$, set
\[
 N_\Sigma(T)=\sum_{i\in T}N_i,\qquad Q_T=(N_\Sigma(T)+kt)/N_\Sigma(T).
\]
By convention, $N_\Sigma(\varnothing)=0$. Here $Q_T$ is the subspace of the common quotient $G/N_\Sigma(T)$ generated by the image of $t$. Set $I=W\sqcup\{*\}$ and for $S\subseteq I$ set $\mathcal N(S)=\sum_{i\in S}N_i$, using the same sum convention as for $N_\Sigma$. On the poset of subspaces of $G$ with the upward-closed topology, let $U_L=\{L'\le G:L\subseteq L'\}$ for each subspace $L\le G$. Write $\mathcal U_I=(U_{N_i})_{i\in I}$ for the resulting cover of the union of these open sets. On this basis, the kernel sheaf $\mathcal F_N$ has sections $L$ over $U_L$ and restriction $L\hookrightarrow L'$ for $U_{L'}\subseteq U_L$. For this description of the kernel sheaf, see~\cite[Section~1]{GII} and~\cite[Section~1]{GIII}. Since $\bigcap_{i\in S}U_{N_i}=U_{\mathcal N(S)}$ for nonempty $S$, the \v{C}ech cochain complex $\check C^\bullet(\mathcal U_I,\mathcal F_N)$ can be written as
\[
 C_W^q(t)=\bigoplus_{S\subseteq I,\ |S|=q+1}\mathcal N(S),\qquad
 (dc)_S=\sum_{i\in S}(-1)^{|\{j\in S:j<i\}|}c_{S\setminus\{i\}} .
\]
For $c\in C_W^q(t)$, the differential formula is evaluated at $|S|=q+2$, using the inclusions $\mathcal N(S\setminus\{i\})\subseteq\mathcal N(S)$.
The deletion maps are coordinate projections. Even when $W=\varnothing$, the fixed index remains, and $C_W^\bullet(t)$ has only the degree-zero term $kt$.

\begin{definition}\label{res4-18.1}
An abstract simplicial complex on a finite set $D$ is a subset $\Delta$ of $2^D$ such that $\varnothing\in\Delta$ and $R\subseteq T\in\Delta$ implies $R\in\Delta$. Its elements are called faces. The dimension of a face $T$ is $|T|-1$. If $\{i\}\in\Delta$, then $i$ is called a vertex. Not every index in the ground set need be a vertex.
\end{definition}

Given $W\subseteq D$, define the induced subcomplex
\[
\Delta|_W=\{T\in\Delta:T\subseteq W\}.
\]

A face maximal under inclusion is called a facet, and the facets form the set $\mathcal F$. A set $B\subseteq D$ is a minimal nonface if $B\notin\Delta$ and every proper subset of $B$ is a face. The collection of all minimal nonfaces is denoted by $\mathcal B_\Delta$. By finiteness, we have two criteria:
\[
T\in\Delta\ \Longleftrightarrow\ \exists F\in\mathcal F,\ T\subseteq F,
\qquad
T\notin\Delta\ \Longleftrightarrow\ \exists B\in\mathcal B_\Delta,\ B\subseteq T .
\]
The first follows by enlarging a face step by step, and the second by shrinking a nonface step by step. We will use the first to choose coordinates and the second to show which cohomological data suffice to recover all the faces.

Let $\widetilde C^p(\Delta;k)$ be the space of functions on the $p$-dimensional faces with values in $k$. Orient the faces using the order on $D$. The empty face gives $\widetilde C^{-1}=k$, and the terms in lower degrees are zero. For any $R\subseteq D$, write $\nu_R(i)=|\{j\in R:j<i\}|$. The differential is
\[
(\delta u)_R=\sum_{i\in R}(-1)^{\nu_R(i)}u_{R\setminus\{i\}} .
\]
From degree $-1$ to degree zero, every vertex receives the same scalar. At the next step, the value on the edge $ij$ with $i<j$ is $u_j-u_i$. Deleting two distinct positions in succession gives opposite signs in the two orders, so $\delta^2=0$. The resulting cohomology is denoted by $\widetilde H^p(\Delta;k)$.

If there are vertices, a degree-zero cocycle is a function that takes the same value at both ends of each edge. After quotienting by the constant functions, the dimension is one less than the number of connected components. If there are no vertices, $k$ is followed by zero, and the only nonzero cohomology group is $\widetilde H^{-1}=k$.

Regrade by the number of indices in each face and set
\begin{equation}\label{eq:18.1}
D_W^q(\Delta)=\widetilde C^{q-1}(\Delta|_W;k),\qquad d_D=\delta .
\end{equation}
Here $D_W^\bullet$ is reindexed without changing the differential. Under the standard shift convention, the differential of $\widetilde C^\bullet[-1]$ is $-\delta$. To obtain a cochain isomorphism to that shift, multiply in degree $q$ by $(-1)^q$, since the multipliers in adjacent degrees differ by a sign.

For $W'\subseteq W$, restriction of cochains to $\Delta|_{W'}$ commutes with the differential, since every subface of a retained face still lies in $\Delta|_{W'}$.

Take any finite-dimensional $G$, with $0\ne t\in G$ and $N_i\le G$. Set
\begin{equation}\label{eq:18.2}
\Delta(t)=\{T\subseteq D:t\notin N_\Sigma(T)\}.
\end{equation}
The empty set belongs to this family. If $R\subseteq T$, then $N_\Sigma(R)\subseteq N_\Sigma(T)$, so if $t$ does not belong to the latter, it does not belong to the former either. Thus $\Delta(t)$ satisfies Definition~\ref{res4-18.1}. For now, write $\Delta=\Delta(t)$.

\begin{theorem}\label{res1-18.2}
Let $G$ be a finite-dimensional vector space over $k$, with $0\ne t\in G$, $N_i\le G$, and $\Delta=\Delta(t)$. For every $W\subseteq D$, there is a degreewise surjective cochain map
\[
P_W:C_W^\bullet(t)\longrightarrow D_W^\bullet(\Delta).
\]
These maps commute with the deletion maps.
Each $P_W$ is a quasi-isomorphism. In particular,
\begin{equation}\label{eq:18.3}
H^q C_W^\bullet(t)\ \simeq\ \widetilde H^{q-1}(\Delta|_W;k).
\end{equation}
For $c\in C_W^q(t)$ and $T\in\Delta|_W$ with $|T|=q$, define $(P_Wc)_T=u_T$ by the following decomposition:
\[
c_{T\cup\{*\}}=n_T+u_Tt,\qquad n_T\in N_\Sigma(T).
\]
This decomposition is unique because $kt\cap N_\Sigma(T)=0$.
\end{theorem}

\begin{proof}
For $u\in D_W^q(\Delta)$, a preimage under $P_W$ is given by
$$
c_S=
\begin{cases}
u_Tt,& S=T\cup\{*\},\ T\in\Delta|_W,\\
0,&\text{otherwise}.
\end{cases}
$$
This choice need not preserve cocycles. For $R\in\Delta|_W$ of size $q+1$, deleting $*$ contributes a term in $N_\Sigma(R)$. Since $*$ comes last,
\[
 (P_Wdc)_R=\sum_{i\in R}(-1)^{\nu_R(i)}(P_Wc)_{R\setminus\{i\}}
 =(\delta P_Wc)_R .
\]
Restriction to $W'\subseteq W$ commutes with $P_W$ since the coefficient of $t$ at each retained face is unchanged.

Let $K^\bullet=\ker P_W$. For $\varnothing\ne T\subseteq W$, the summands at $T$ and $T\cup\{*\}$ in $K^\bullet$ are both $N_\Sigma(T)$. Indeed, for a nonface $T$ we have $N_\Sigma(T)+kt=N_\Sigma(T)$. The summand at $\{*\}$ is zero.

For $c\in K^q$ and $q>0$, define $hc\in K^{q-1}$ by
$$
(hc)_T=
\begin{cases}
(-1)^q c_{T\cup\{*\}},& *\notin T,\\
0,& *\in T .
\end{cases}
$$
Take $h=0$ in degree zero. At a position containing $*$ only the deletion of $*$ in $dh$ contributes, with sign $(-1)^q(-1)^q=1$. For $R\subseteq W$ of size $q+1$,
$$
\begin{aligned}
(dhc)_R&=\sum_{i\in R}(-1)^{q+\nu_R(i)}c_{(R\setminus\{i\})\cup\{*\}},\\
(hdc)_R&=c_R-\sum_{i\in R}(-1)^{q+\nu_R(i)}c_{(R\setminus\{i\})\cup\{*\}} .
\end{aligned}
$$
For a singleton $R$ the sums vanish since $c_{\{*\}}=0$. Hence $dh+hd=1$ on $K^\bullet$.

If $P_Wc=u$ and $\delta u=0$, then $dc\in K^{q+1}$. The lift $c-hdc$ still maps to $u$ and
$$
d(c-hdc)=dc-(1-hd)dc=0 .
$$
If $dc=0$ and $P_Wc=\delta v$, choose $b$ with $P_Wb=v$. The cocycle $c-db$ lies in $K^q$, so $c-db=dh(c-db)$. Thus $c$ is a coboundary.
\end{proof}

\begin{example}[Boundary of a triangle]

Take $D=\{1,2,3\}$, $G=k^3$, $N_i=ke_i$, and $t=e_1+e_2+e_3$. Then $\Delta(t)=\partial\Delta^2$. Writing strings such as $123$ for sets of indices, for $W=123,12,1,\varnothing$ the complexes $D_W^\bullet$ are, respectively,
\[
 k\longrightarrow k^3\longrightarrow k^3,\qquad
 k\xrightarrow{(1,1)}k^2\xrightarrow{(-1,1)} k,\qquad
 k\xrightarrow{1}k,\qquad k[0].
\]
The middle two complexes are exact. The first and last each have one-dimensional cohomology, concentrated in degrees two and zero, respectively.
Take $W=123$ and, in $D_W^2$, set the coefficient of the edge $12$ to one and all others to zero. The values of every coboundary of a degree-one cochain on the three edges satisfy $u_{12}-u_{13}+u_{23}=0$, so this cocycle represents a nonzero class.

As above, start with $c_{12*}=t$ and set all other components to zero. The only possibly nonzero component of its differential is at $123*$, where the value is
\[
(dc)_{123*}=c_{23*}-c_{13*}+c_{12*}-c_{123}=t.
\]
Thus this preimage is not yet closed. Since $N_\Sigma(123)=G$, the component indexed by $123$, which does not contain the star, can be assigned the value $t$. This is exactly what subtracting $hdc$ does, since $h$ contributes a minus sign in degree three. We obtain the closed cochain
\[
c'_{12*}=t,\qquad c'_{123}=t,\qquad c'_{13*}=c'_{23*}=0 .
\]
Deleting index $3$ leaves only $c'_{12*}=t$. This is the differential of the degree-one cochain $b$ obtained by setting $b_{2*}=t$ and all other components to zero. Deleting $1$ or $2$ makes the representative itself zero. This verifies directly that the class in the full complex is nonzero but all three deletions send it to zero.

This computation also shows how equation \eqref{eq:18.3} uses the original observations. The value on the edge $12$ is the scalar coordinate of the image of $c'_{12*}$ in $Q_{12}$, with the image of $t$ as the basis vector. Writing a representative in the original kernel complex may also require a set that is not a face of $\Delta$. If we removed all nonfaces from the original complex at the outset, there would be no place for the $123$ component that canceled the differential.

\end{example}

\subsection{Facet representations and deletion maps}\label{s:18.7}

We are given only $\Delta$ and no longer assume that it comes from vectors. To make $F$ a face, we can choose a linear functional that, for every $i\in F$, annihilates the corresponding $N_i$ but takes the value one at $t$. If we reserve a separate functional for each facet, the simplest choice is to use coordinate projections.

\begin{theorem}\label{res1-18.3}
Let $\mathcal F$ be the family of facets of $\Delta$. Set
\begin{equation}\label{eq:18.4}
G=k^{\mathcal F},\qquad t=\sum_{F\in\mathcal F}e_F,\qquad
N_i=\langle e_F:F\in\mathcal F,\ i\notin F\rangle .
\end{equation}
Since the empty face lies in a facet, $\mathcal F\ne\varnothing$ and hence $t\ne0$.
Then $\Delta(t)=\Delta$. After adjoining $N_*=kt$, equation \eqref{eq:18.3} holds simultaneously for all $W$.
\end{theorem}

\begin{proof}
By \eqref{eq:18.4},
\[
N_\Sigma(T)=\langle e_F:\text{some }i\in T\text{ lies outside }F\rangle
=\langle e_F:T\not\subseteq F\rangle .
\]
Since every coordinate of $t$ is one,
$$
t\notin N_\Sigma(T)
\iff T\subseteq F\text{ for some }F\in\mathcal F
\iff T\in\Delta .
$$
Now \eqref{eq:18.2} gives $\Delta(t)=\Delta$, and Theorem~\ref{res1-18.2} gives the cohomology assertion.
\end{proof}

When $\Delta=2^D$, the only facet is $D$, and $N_i=0$ for every index. If $\Delta=\{\varnothing\}$, the only facet is $\varnothing$, and $N_i=G=k$ for every index. Both cases are covered by equation \eqref{eq:18.4}. For general $\Delta$, there is no need to choose new coordinates when restricting to $W$, even if some of the $F\cap W$ coincide or are no longer maximal.

\begin{example}[Restriction maps]

Take a quadrilateral with facets $12,23,34,14$, and order the coordinates accordingly. By equation \eqref{eq:18.4},
\[
\begin{array}{ll}
N_1=\langle e_{23},e_{34}\rangle,&N_2=\langle e_{34},e_{14}\rangle,\\
N_3=\langle e_{12},e_{14}\rangle,&N_4=\langle e_{12},e_{23}\rangle .
\end{array}
\]
For each of the two diagonals $13,24$, the corresponding kernels sum to $G$. For each edge, however, the sum omits the coordinate of that edge. Thus the quotient complex $D_D^\bullet(\Delta)$ on the full index set has three terms $k,k^4,k^4$. The last differential sends $(a_i)$ to
\[
(a_2-a_1,\ a_3-a_2,\ a_4-a_3,\ a_4-a_1).
\]
The image is characterized by $u_{12}+u_{23}+u_{34}-u_{14}=0$. Thus the degree-two cohomology is one-dimensional. On restriction to any three vertices, the two remaining edges form a path, and solving for the potential vertex by vertex along the path eliminates any edge values.

Degree one behaves differently. If we keep only $13$, the difference $a_3-a_1$ gives a one-dimensional cohomology group. If we keep only $24$, the difference $a_4-a_2$ again gives a one-dimensional group. Neither class comes from restricting a degree-one class on the full index set. To see a nonzero restriction map, add an isolated vertex $5$ and extend the four original kernels by a fifth coordinate as in equation \eqref{eq:18.4}.

The degree-two class on the quadrilateral now extends by zero to the complex containing $5$ and is still a generator after deleting $5$. Now take the function that is zero on the quadrilateral and one at $5$. It gives a degree-one class whose difference is still one on restriction to $15$ but is zero on restriction to $13$. Theorem~\ref{res1-18.2} determines the values of all these maps.

\end{example}

Fix $i\in D$ and first assume that $\{i\}\in\Delta$. Define the link of vertex $i$ by
\[
\operatorname{lk}_\Delta i
=\{T\subseteq D\setminus\{i\}:T\cup\{i\}\in\Delta\}.
\]
Let $\bar t$ be the image of $t$ in $G/N_i$. It is nonzero because $\{i\}$ is a face. For each $j\in D\setminus\{i\}$, let $\bar N_j=(N_j+N_i)/N_i$ be the image of $N_j$ in $G/N_i$. Then $\bar t$ belongs to $\sum_{j\in T}\bar N_j$ if and only if $t\in N_i+N_\Sigma(T)$. Thus the quotient arrangement gives exactly the link. By contrast, simply deleting $i$ without taking the quotient gives $\Delta|_{D\setminus\{i\}}$.

Temporarily put $i$ first among the deletable indices and keep the star last. Under this reordering, multiply each cochain coordinate by the sign of the permutation on its face. Let $W\subseteq D\setminus\{i\}$. In $D_{W\cup\{i\}}^q$, split the components into those not containing $i$, denoted by $x$, and those containing $i$, denoted by $y$. After removing the initial $i$, the latter belong to $D_W^{q-1}(\operatorname{lk}_\Delta i)$. Thus
\begin{equation}\label{eq:18.5}
d(x,y)=(\delta x,\ x|_{\operatorname{lk}}-\delta y).
\end{equation}
In the second component, omitting $i$ gives the restriction of $x$. Omitting an index in any other position introduces a minus sign because $i$ precedes it. This is the differential of the homotopy fiber of the restriction map $D_W^\bullet(\Delta)\to D_W^\bullet(\operatorname{lk}_\Delta i)$. The corresponding long exact sequence contains the segment
\[
H^q C_{W\cup\{i\}}^\bullet(t)\longrightarrow H^q C_W^\bullet(t)
\longrightarrow \widetilde H^{q-1}((\operatorname{lk}_\Delta i)|_W;k)
\longrightarrow H^{q+1} C_{W\cup\{i\}}^\bullet(t).
\]
The middle arrow is induced by the quotient map in~\cite[Eq.~(4.2)]{GIII}, since the coefficient of $t$ is preserved as the coefficient of $\bar t$ on the faces retained in the link. If $\{i\}$ is absent, the shifted simplicial cochain complex has no coordinates indexed by faces containing $i$. Deletion is therefore an isomorphism on these cochain complexes and induces an isomorphism on kernel-complex cohomology by Theorem~\ref{res1-18.2}, without applying the theorem to the zero vector $\bar t$.

The cohomology on the full index set alone generally does not determine $\Delta$. For example, both a path with two edges and a filled triangle have zero reduced cohomology in every degree. The situation is different if the cohomology is known for each labeled subset.

\begin{proposition}\label{res0-18.4}
Among nonempty $W\subseteq D$, the inclusion-minimal sets for which $H^qC_W^\bullet(t)\ne0$ holds in some degree are precisely the minimal nonfaces. For such a set $W$, the only nonzero cohomology is in degree $|W|-1$ and is one-dimensional.
\end{proposition}

\begin{proof}
Let $n=|W|\ge1$ and let $a$ be the first vertex of $W$. On the augmented cochains of the full simplex, graded by $A^q=\widetilde C^{q-1}(2^W;k)$ as in \eqref{eq:18.1}, define $s$ of degree $-1$ by
$$
(su)_R=
\begin{cases}
u_{\{a\}\cup R},&a\notin R,\\
0,&a\in R .
\end{cases}
$$
If $a\notin R$, deleting $a$ in $(s\delta u)_R$ gives $u_R$. The other terms cancel those of $(\delta s u)_R$ since $\nu_{\{a\}\cup R}(i)=1+\nu_R(i)$ for $i\in R$. If $a\in R$, only the term deleting $a$ in $(\delta s u)_R$ survives. Thus $\delta s+s\delta=1$.

By Theorem~\ref{res1-18.2}, we may compute the cohomology of $C_W^\bullet(t)$ using $D_W^\bullet(\Delta)$. If $W$ is a face, this is the exact complex $A^\bullet$. If $W$ is a minimal nonface, we delete only $A^n=k$. Exactness in the lower degrees is unaffected, and the deleted differential induces the isomorphism
$$
A^{n-1}/\delta A^{n-2}\longrightarrow A^n=k,\qquad
[u]\longmapsto\delta u .
$$
The only nonzero cohomology is therefore $k$ in degree $n-1$. For $n=1$ this is the empty-face term in degree zero.

Every nonempty $W$ with nonzero cohomology contains a minimal nonface, and every proper nonempty subset of a minimal nonface is a face. This proves the assertion in both directions.
\end{proof}

It is essential here to exclude $W=\varnothing$. For every $\Delta$, the computation for $W=\varnothing$ gives $H^0 C_\varnothing^\bullet(t)\simeq k$. Once the minimal sets above are known, removing every set containing any of them recovers $\Delta$. This recovers only the family of faces: the same family can have many different subspace realizations.

\subsection{Multigrading and the coefficient field}\label{s:18.11}

In~\cite[Section~8]{GIII}, a diagram on the Boolean lattice defines a multigraded module. Take $S=k[x_i:i\in D]$, and for $T\subseteq D$ write $x_T=\prod_{i\in T}x_i$. Define
\[
I_\Delta=(x_B:B\in\mathcal B_\Delta),\qquad k[\Delta]=S/I_\Delta .
\]
The latter is called the Stanley--Reisner ring of $\Delta$. If there are no minimal nonfaces, the ideal is zero. A monomial $x^{\mathbf a}$ is divisible by some $x_B$ with $B\in\mathcal B_\Delta$ if and only if its support contains a minimal nonface. Thus its class in the quotient ring is nonzero exactly when its support is a face.

Now consider $Q_T$. When $T$ is a face, take $\bar t$ as the basis element. If $T\subseteq R$ and $R$ is still a face, the quotient map sends the basis element to the basis element. If $R$ is not a face, the target is zero. Let $\mathcal M$ be the multigraded $S$-module associated with the quotient diagram. For each $\mathbf a\in\mathbb N^D$, its component $\mathcal M_{\mathbf a}=Q_{\operatorname{supp}\mathbf a}$ can be identified with the corresponding component of $k[\Delta]$ as follows:
\[
Q_{\operatorname{supp}\mathbf a}\longrightarrow k[\Delta]_{\mathbf a},
\qquad u\bar t\longmapsto u x^{\mathbf a}.
\]
On a nonface, take the unique zero map. When multiplication by $x_i$ leaves the support unchanged, the coefficient is unchanged. When multiplication by $x_i$ enlarges the support from $T$ to $T\cup\{i\}$, it acts by the quotient map $Q_T\to Q_{T\cup\{i\}}$. This proves the graded module isomorphism.

The element $\bar t$ at the empty set generates the whole module. The surjection $S\to\mathcal M$ it defines has kernel exactly $I_\Delta$, so we can transport the quotient ring multiplication to the module. An arbitrary quotient diagram need not be generated by a single element at the empty set. Nor do we construct a cup product from the deletion maps between cohomology groups here.

To use~\cite[Eq.~(8.2)]{GIII} directly, restore the second copy of the same fixed kernel. In $G/N_\Sigma(T)$, the images of both fixed kernels are $Q_T$. The complex for the fixed part is
\[
Q_T\oplus Q_T\longrightarrow Q_T,\qquad (u,v)\longmapsto v-u .
\]
The diagonal $u\mapsto(u,u)$ commutes with the quotient maps and is the kernel of the surjection $(u,v)\mapsto v-u$. Thus the fixed part is quasi-isomorphic to $T\mapsto Q_T$ in degree zero, as after the proof of~\cite[Theorem~8.1]{GIII}.

Deleting the duplicate gives $C_W^\bullet(t)$. Order the retained copy of $*$ last. In the kernel of deletion, every index set contains the duplicate, so adjoining $*$ does not change its summand. The contraction of Theorem~\ref{res1-18.2}, with this order, contracts the kernel. Deletion therefore induces an isomorphism on cohomology.

Write $\beta_{p,\mathbf a}(M)$ for the multigraded Betti number of $M$ in homological degree $p$ and multidegree $\mathbf a$, and let $\mathbf1_W\in\mathbb N^D$ be the indicator vector of $W\subseteq D$. Combining~\cite[Eq.~(8.2)]{GIII} with \eqref{eq:18.3}, we obtain, for $p\ge0$,
\begin{equation}\label{eq:18.6}
\begin{aligned}
\beta_{p,\mathbf1_W}(k[\Delta])
&=\dim_k H^{|W|-p}C_W^\bullet(t)\\
&=\dim_k\widetilde H^{|W|-p-1}(\Delta|_W;k).
\end{aligned}
\end{equation}
This is the multigraded form of Hochster's formula for $S/I_\Delta$~\cite[Corollary~7.13]{FMS}. When every singleton is a face, summing over $W$ gives Hochster's original formula for the total Betti numbers~\cite[Theorem~5.1]{Hochster}. For $I_\Delta$ itself, the reduced cohomology degree is $|W|-p-2$. For example, for the boundary of a triangle, $|W|=3$, and the first reduced cohomology of the circle requires $3-p-1=1$, hence $p=1$, which corresponds exactly to the defining relation $x_1x_2x_3=0$ in the quotient ring.

We define the regularity $\operatorname{reg}M$ using graded Betti numbers: over all positions with $\beta_{p,\mathbf a}(M)\ne0$, take the maximum of $|\mathbf a|-p$, where $|\mathbf a|=\sum a_i$. If some $a_i\ge2$, multiplication by $x_i$ is invertible between the paired homogeneous components in the Koszul calculation following the proof of~\cite[Theorem~8.1]{GIII}. The contraction there gives $\beta_{p,\mathbf a}(k[\Delta])=0$ for every $p$. Thus
\begin{equation}\label{eq:18.7}
\operatorname{reg}k[\Delta]
=\max\{q:\text{some }W\subseteq D\text{ satisfies }H^q C_W^\bullet(t)\ne0\}.
\end{equation}
The empty set supplies zero as a candidate. Equation \eqref{eq:18.7} retains the highest degree but forgets which sets of indices attained it. Section~\ref{s:19.15} gives a family with constant regularity and unbounded minimum representation dimension.

Relabel the quadrilateral of Section~\ref{s:18.7} by grouping its opposite vertices into two pairs. Its faces are exactly the sets containing at most one vertex from each pair. More generally, given $h\ge1$ pairs of indices $(i,+),(i,-)$, let $\Delta_h$ consist of all sets satisfying this rule. Each facet contains exactly one index from each pair, so there are $2^h$ facets. Equation \eqref{eq:18.4} requires $2^h$ coordinates.

One extra coordinate per pair suffices. Let
\begin{equation}\label{eq:18.8}
G=k^{h+1},\quad t=e_0,\quad
N_{i,+}=ke_i,\qquad N_{i,-}=k(e_i+e_0).
\end{equation}
Both indices of pair $i$ give $t=(e_i+e_0)-e_i$. Otherwise, for a set meeting each pair at most once, any expression for $t$ would have the form
$$
e_0=\sum_{i\in J}a_i(e_i+b_i e_0),\qquad b_i\in\{0,1\}.
$$
Comparing the $e_i$-coordinates gives $a_i=0$ for every $i\in J$, a contradiction in any characteristic.

For example, when $h=2$, take the two pairs to be $13,24$. In three-dimensional space, the four directions $e_1,e_2,e_1+e_0,e_2+e_0$ give the quadrilateral of Section~\ref{s:18.7}. The two arrangements have different source dimensions, but equation \eqref{eq:18.3} identifies their deletion computations with the same cochain complex for each choice of retained indices.

Order the pairs, putting the positive index first within each pair. For a given $W$, let $m_i\in\{0,1,2\}$ be the number of indices from pair $i$ that belong to $W$. Within each pair, the only choices are the empty set and the singletons of retained indices. Putting the empty set in degree zero and the singletons in degree one gives the complex
\[
E_i^\bullet=(k\longrightarrow k^{m_i}),\qquad u\longmapsto(u,\ldots,u).
\]
A face chooses at most one index per pair. Adding a vertex in pair $i$ has sign $(-1)^{q_1+\cdots+q_{i-1}}$ if the preceding pairs contribute $q_1,\ldots,q_{i-1}$ vertices. Hence
$$
D_W^\bullet(\Delta_h)\simeq\bigotimes_{i=1}^h E_i^\bullet .
$$
For $m_i=0$ only degree zero remains. For $m_i=1$ the differential is the identity. For $m_i=2$ use $k^2=k(1,1)\oplus k(0,1)$ and cancel the diagonal with degree zero. A contraction on factor $i$ extends to the product with sign $(-1)^{q_1+\cdots+q_{i-1}}$, so every summand with a contractible factor drops out. By \eqref{eq:18.3},
$$
H^q C_W^\bullet(t)\simeq
\begin{cases}
k,& W\text{ is a union of exactly }q\text{ complete pairs},\\
0,&\text{otherwise}.
\end{cases}
$$
This includes $W=\varnothing$ for $q=0$. By \eqref{eq:18.6} each union of $s$ pairs gives $\beta_{s,\mathbf1_W}=1$, at $\binom hs$ positions.

The largest possible $s$ is $h$, attained by taking all the indices, so $\operatorname{reg}k[\Delta_h]=h$. For $h=2$, the nonzero positions are the empty set, the two diagonals, and the whole quadrilateral, in that order. This accounts for the quadrilateral computation in Section~\ref{s:18.7}.

\begin{example}[Dependence on the coefficient field]

All coordinates of the generating vectors in equation \eqref{eq:18.4} are zero or one. Even with the integer coordinates fixed, reduced cohomology can still depend on the coefficient field. Consider the following ten triangles and all their faces:
\begin{equation}\label{eq:18.9}
123,\ 124,\ 135,\ 146,\ 156,\quad
236,\ 245,\ 256,\ 345,\ 346 .
\end{equation}
This is a triangulation of the real projective plane. To see how the triangles are glued, rename vertex $1$ as $o$ and relabel $2,3,5,6,4$ as $v_0,\ldots,v_4$, respectively, with subscripts taken modulo five. The five triangles containing $o$ are $o\,v_i\,v_{i+1}$ and form a pentagonal disk. The remaining five are $v_i\,v_{i+1}\,v_{i+3}$.

The latter group forms a M{\"o}bius band. The base edge of each triangle is an edge of the pentagon, and the other two edges are diagonals. Denote the oriented diagonals by $d_j=(v_j,v_{j+2})$. The boundary of triangle $i$ traverses its base edge, $d_{i+1}$, and $d_{i+3}$, in that order. Thus along its two diagonals it meets the two triangles whose indices differ from its own by two in either direction. Five steps of size two return to the starting point.

Cut along one diagonal, separating its endpoints as well. This leaves a strip of five triangles joined end to end. Gluing each new triangle along one edge gives a disk. After the ends are rejoined, the reference orientations described above induce the same direction on each shared diagonal. A consistent orientation would therefore require opposite signs relative to those reference orientations on adjacent triangles. After five sign reversals around the cycle, the starting triangle would have the opposite sign. Thus the disk strip is closed by a twisted identification of its ends. The five base edges form its single boundary component.

Capping this boundary with the disk above gives the real projective plane. This can also be seen from the disk model with antipodal boundary points identified: remove a small disk at the center and identify antipodal points on the outer boundary of the remaining annulus to obtain a M{\"o}bius band. We now compute by direct elimination, without using the classification of surfaces or known homology tables.

\end{example}

Let $u$ be a one-cocycle on \eqref{eq:18.9}, with $u(y,x)=-u(x,y)$. Choose $b(o)=0$ and $b(v_i)=u(o,v_i)$. Then
$$
(u-\delta b)(o,v_i)=u(o,v_i)-b(v_i)+b(o)=0 .
$$
This representative is unique since a function whose coboundary vanishes on all radial edges is constant.

The cocycle condition on the first five triangles then forces all five base-edge values to be zero. Let $x_j$ denote the remaining value on $d_j$. With the orientations above, the last five equations are
\[
x_{i+1}+x_{i+3}=0\qquad (i\in\mathbb Z/5).
\]
Proceeding in steps of two gives $x_2=-x_0$, $x_4=x_0$, $x_1=-x_0$, $x_3=x_0$, and finally $x_0=-x_3$. The only remaining condition is $2x_0=0$. Thus the first reduced cohomology is one-dimensional in characteristic two and zero in every other characteristic.

Every vertex is connected to $o$, so after augmentation all cohomology below degree one vanishes. By equation \eqref{eq:18.1}, the four terms have dimensions $1,6,15,10$ in order, and the first two maps have ranks $1,5$. If the dimension just computed is $b$, the third map has kernel of dimension $5+b$, rank $15-(5+b)=10-b$, and cokernel of dimension $b$.

Thus, using the ten-dimensional arrangement in \eqref{eq:18.4} and taking all six deletable indices, we obtain
\[
H^q C_D^\bullet(t)\simeq
\begin{cases}
k,&\operatorname{char}k=2,\ q=2,3,\\
0,&\text{otherwise}.
\end{cases}
\]
In characteristic two, assign one to every diagonal and zero to every other edge, then apply the correction from Section~\ref{s:18.1} to obtain a degree-two representative in the original kernel complex.

Take a field of characteristic other than two. The preceding computation gave zero for the full family, but all three edges of $125$ are faces of triangles listed in \eqref{eq:18.9}, while the triangle $125$ itself is not listed. Thus $125$ is a minimal nonface, and Proposition~\ref{res0-18.4} gives $H^2 C_{125}^\bullet(t)=k$.

Every two-cochain is a cocycle, and a cochain on $\Delta|_W$ extends by zero on the remaining triangles. Restriction preserves coboundaries, so it induces a surjection
$$
\widetilde H^2(\Delta;k)\longrightarrow\widetilde H^2(\Delta|_W;k).
$$

If $\operatorname{char}k\ne2$, degree three therefore vanishes for every subfamily. In characteristic two the full family contributes in degree three. Since $\dim\Delta=2$, the regraded simplicial cochains satisfy $D_W^q(\Delta)=0$ for $q>3$. By \eqref{eq:18.3} and \eqref{eq:18.7},
\[
\operatorname{reg}k[\Delta]=
\begin{cases}3,&\operatorname{char}k=2,\\2,&\operatorname{char}k\ne2.\end{cases}
\]

To reduce the ambient dimension, the coordinates allocated to different facets in \eqref{eq:18.4} must be shareable. First, regard the separating functional required for a facet as a point. If several facets contain $i$, the corresponding points must all satisfy the same system of affine equations determined by $N_i$.

\section{Affine nerves and dimension bounds}\label{s:19.1}

As before, take a field $k$, a finite ground set $D$, and a simplicial complex $\Delta$ containing the empty face. A realization consists of a finite-dimensional vector space over $k$, denoted by $G$, a nonzero vector $t$, and labeled subspaces $N_i\le G$, subject to
\begin{equation}\label{eq:19.1}
T\in\Delta\quad\Longleftrightarrow\quad
t\notin N_\Sigma(T)\qquad(T\subseteq D).
\end{equation}

\begin{definition}\label{res4-19.1}
Let $\mu_k(\Delta)$ be the minimum of $\dim_k G$ over all such realizations. Section~\ref{s:18.7} gives a realization, so if $f=|\mathcal F|$, then $1\le\mu_k(\Delta)\le f$. The fixed kernel $kt$ is already contained in $G$ and does not count as an extra dimension.
\end{definition}

Every label is retained in \eqref{eq:19.1}. If $\{i\}$ is missing, we must have $t\in N_i$. If $i$ belongs to every facet, then adding it to any face still gives a face, so we may take $N_i=0$. The two requirements are exactly opposite.

When $\Delta=2^D$, we may take $G=kt$ with $N_i=0$ for all indices, so $\mu_k=1$. In what follows, whenever $\Delta\ne2^D$, we have $D\notin\Delta$ and hence $t\in N_\Sigma(D)$. Restricting $G$ to $N_\Sigma(D)$ does not change which sets are faces. Thus, in a minimum-dimensional realization, we may assume that the kernels span $G$.

The four-dimensional realization in Section~\ref{s:18.7} has four two-dimensional kernels, and the three-dimensional realization in Section~\ref{s:18.11} has four one-dimensional kernels. The sums of the kernel dimensions are eight and four, respectively.

For a linear subspace $U\le G$, write $U^\perp$ for the set of all functionals in $G^*$ that annihilate $U$. We use the natural pairing without choosing an inner product. The following equivalence is the key step from \eqref{eq:19.1} to the geometric model:
\begin{equation}\label{eq:19.2}
t\notin U\quad\Longleftrightarrow\quad
\exists\lambda\in U^\perp,\quad \lambda(t)=1 .
\end{equation}
If such a $\lambda$ exists, then $t$ cannot belong to $U$. Conversely, first define a linear functional on $U+kt$ by $u+ct\mapsto c$. Since the sum is direct, the rule determines the functional uniquely. Extend a basis of the sum to a basis of $G$ and set the functional to zero on the added basis vectors to obtain the desired functional.

An affine subspace of a vector space is a set of the form $p+L$, where $L$ is a linear subspace called the direction space. Its dimension is defined to be $\dim L$. In this section we also allow the empty set as the solution set of an inconsistent system of equations, without assigning it a dimension.

Let $d=\dim G$ and take the following subsets of $G^*$:
\[
H_t=\{\lambda:\lambda(t)=1\},\qquad L_i=H_t\cap N_i^\perp .
\]
Choose a functional with $\lambda_0(t)=1$. Then $H_t=\lambda_0+(kt)^\perp$, of dimension $d-1$. Each $L_i$ is the solution set of a system of affine equations in $H_t$. If $t\in N_i$, this set is empty. If $N_i=0$, it is all of $H_t$.

Take any $T\subseteq D$. A functional annihilates every $N_i$ with $i\in T$ if and only if it annihilates their sum. Thus
\begin{equation}\label{eq:19.3}
\bigcap_{i\in T}L_i=H_t\cap N_\Sigma(T)^\perp .
\end{equation}
The empty intersection is understood to be all of $H_t$. By \eqref{eq:19.2}, the intersection is nonempty if and only if $T$ is a face.

\begin{definition}\label{res4-19.2}
Given a family $(L_i)_{i\in D}$ of solution sets of affine systems in a common affine space $k^a$, its nerve is
\[
\operatorname{Nrv}(L)=\{T\subseteq D:\bigcap_{i\in T}L_i\ne\varnothing\}.
\]
The empty intersection is $k^a$, which is a single point when $a=0$. If an intersection is nonempty, dropping any number of conditions leaves it nonempty, so the nerve is a simplicial complex. Let $a_k(\Delta)$ be the least $a$ for which a family $(L_i)_{i\in D}$ in $k^a$ has $\operatorname{Nrv}(L)=\Delta$, allowing individual solution sets to be empty. We have already shown that $a_k(\Delta)\le\mu_k(\Delta)-1$.
\end{definition}

Pairwise intersections determine only part of the nerve. In $k^2$, take
\[
L_1=\{x=0\},\qquad L_2=\{y=0\},\qquad L_3=\{x+y=1\}.
\]
The intersections $L_1\cap L_2$, $L_1\cap L_3$, and $L_2\cap L_3$ consist of the single points $(0,0)$, $(0,1)$, and $(1,0)$, respectively, but no point lies on all three lines. If the right-hand side of the third equation is changed to zero, every pair still intersects, and now the origin satisfies all three equations. The first system gives the boundary of a triangle; the second gives the full simplex. The two systems remain distinguishable over the field with two elements.

In both families, every two-element subfamily has a common solution. For linear realizations of these two nerves, \eqref{eq:18.3} identifies the degree-two kernel-complex cohomology on all three labels with the first reduced cohomology of the nerve. It is one-dimensional for the boundary of the triangle and zero for the full simplex.

The nerve depends only on whether the intersections are nonempty. We do not equip $k$ with a topology or use any theorem asserting a homotopy equivalence between the union and the nerve.

Conversely, suppose each $L_i\subseteq k^a$ is an affine subspace or the empty set. Set
\[
G=\operatorname{Aff}(k^a,k)
=\{c+\ell(x):c\in k,\ \ell\in(k^a)^*\},
\qquad t=1 .
\]
This is the vector space of affine linear functions. The constant function one and the $a$ coordinate functions are linearly independent: evaluating first at zero and then at each standard basis vector determines the coefficients. Thus $\dim G=a+1$, even over a finite field. Set
\[
N_i=\{g\in G:g(x)=0\text{ for every }x\in L_i\}.
\]
If $L_i=\varnothing$, the condition is vacuous and $N_i=G$. If $L_i=p+U$ is nonempty, choose a basis of $U^\perp$, denoted by $\ell_1,\ldots,\ell_m$. The functions $\ell_j(x-p)$ all belong to $N_i$, and their common zero set is exactly $p+U$, since any vector outside $U$ can be separated by \eqref{eq:19.2}. Thus the common zero set of all functions in $N_i$ is exactly $L_i$.

If the solution sets indexed by $T$ have a common point $p$, then every function in $N_\Sigma(T)$ vanishes at $p$, so the constant function one does not belong to that sum. If there is no common point, write the basis functions of each $N_i$ as equations and combine them into a system $Ax=b$. The system has no solution precisely when $b\notin\operatorname{im}A$. Applying \eqref{eq:19.2} again, we can choose a row vector $u$ satisfying $uA=0$ and $ub=1$. Thus
\[
u(b-Ax)=1 .
\]
The entries of $b-Ax$ are the affine functions defining the combined system, and each belongs to one of the $N_i$ with $i\in T$. Thus their linear combination gives $1\in N_\Sigma(T)$. This recovers \eqref{eq:19.1} from the nerve. The case $T=\varnothing$ is included, since an empty system of equations always has a solution.

\begin{theorem}\label{res1-19.3}
For any field and any complex as in Definition~\ref{res4-18.1}, we have
\begin{equation}\label{eq:19.4}
\boxed{\ \mu_k(\Delta)=a_k(\Delta)+1.\ }
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{eq:19.3} a realization of dimension $\mu_k(\Delta)$ gives $a_k(\Delta)\le\mu_k(\Delta)-1$. Conversely, the construction in Section~\ref{s:19.1} gives $\mu_k(\Delta)\le a_k(\Delta)+1$.
\end{proof}

The round-trip construction for affine nerves takes the following precise form. Starting from $G$, define
\[
G\longrightarrow\operatorname{Aff}(H_t,k),\qquad
v\longmapsto(\lambda\mapsto\lambda(v)).
\]
If the function on the right is zero, taking differences of arbitrary pairs of points shows that every functional in $(kt)^\perp$ annihilates $v$. Hence $v\in kt$, and evaluating at any point and using the zero value gives $v=0$. The domain and codomain have the same dimension, so the map is an isomorphism, and $t$ corresponds to the constant function one.

If $L_i$ is nonempty, choose $\lambda_i\in L_i$. Then $L_i=\lambda_i+(N_i+kt)^\perp$. A vector that evaluates to zero everywhere on $L_i$ must belong to $N_i+kt$, and $\lambda_i(v)=0$ then implies $v\in N_i$. Thus such a kernel is recovered unchanged. If $L_i$ is empty, the round trip gives all of $G$, whereas the original kernel could be any subspace containing $t$.

Starting from the affine space, each $\lambda\in\operatorname{Aff}(k^a,k)^*$ satisfying $\lambda(1)=1$ is determined by its values on the coordinate functions and is precisely evaluation at the point with those coordinates. Thus the solution sets are recovered unchanged as well. This shows that \eqref{eq:19.4} still holds when singleton faces are missing and identifies what information about the kernels is lost.

\begin{example}[Quadrilateral]

Use $1,3$ to label $x=0,x=1$, respectively, and $2,4$ to label $y=0,y=1$, respectively. In $G=\langle1,x,y\rangle$ we obtain
\[
t=1,\qquad N_1=kx,\quad N_3=k(x-1),\quad
N_2=ky,\quad N_4=k(y-1).
\]
The differences $x-(x-1)$ and $y-(y-1)$ both give one. For any pair of adjacent indices, evaluation at their intersection point shows that the sum of the corresponding kernels does not contain the constant function one. This is exactly the form of \eqref{eq:18.8} after a change of basis and allowing the generators to be scaled by nonzero scalars, for instance by setting $e_0=1,e_1=-x,e_2=-y$.

Order the four intersection points as $12,23,34,14$. For $g=c+ux+vy$, write $g_{ij}$ for its value at the intersection of the lines labeled $i$ and $j$. In the order just specified, the four values are
\[
(c,\ c+u,\ c+u+v,\ c+v).
\]
Thus the following relation spans the space of linear relations among the four values:
\begin{equation}\label{eq:19.5}
g_{12}-g_{23}+g_{34}-g_{14}=0.
\end{equation}
The space of relations is one-dimensional because the first three values already determine $c,u,v$. The quadruples of values form a three-dimensional subspace of $k^4$. The all-ones vector and the evaluation vectors of the four kernels above all lie in this subspace. The common zero coordinates of the evaluation vectors of $N_i$ are exactly those indexed by edges containing $i$. The three-dimensional realization can thus be seen directly within the four coordinates of \eqref{eq:18.4}.

There are two steps here. First, shrink each original two-dimensional kernel to a one-dimensional subspace satisfying \eqref{eq:19.5}. Then restrict the ambient space to the common three-dimensional space. If the original vectors are simply projected into an arbitrary three-dimensional quotient, a sum of subspaces that did not contain $t$ may come to contain its image. Section~\ref{s:20.1} uses matrices to control this step explicitly.

\end{example}

\subsection{Facets and cohomological lower bounds}\label{s:19.7}

In any nerve representation, choose, for each facet $F$, a point $p_F$ in the corresponding intersection. If $i\notin F$ but $p_F\in L_i$, then the sets indexed by $F\cup\{i\}$ also have a common point, contradicting maximality. Thus
\begin{equation}\label{eq:19.6}
\{i\in D:p_F\in L_i\}=F .
\end{equation}
In particular, the points chosen for distinct facets are distinct. Over a finite field with $Q$ elements, denoted by $\mathbf F_Q$, an affine space of dimension $a$ has $Q^a$ points, so $f\le Q^a$. Since the minimum affine dimension is $\mu_{\mathbf F_Q}(\Delta)-1$, we obtain
\begin{equation}\label{eq:19.7}
\mu_{\mathbf F_Q}(\Delta)\ge 1+\lceil\log_Q f\rceil .
\end{equation}
This counts all facets at once. If some $L_i$ is a nonempty proper affine subspace of the ambient space, the number of facets containing $i$ is at most $Q^{a-1}$. For several indices, the same count can be made in the intersection of the corresponding subspaces.

Once these points have been chosen, each $L_i$ can be shrunk to
\[
L_i'=\operatorname{aff}\{p_F:i\in F\}.
\]
The affine hull of a nonempty set of points is the smallest affine subspace containing them. Choose a point $p$ in the set. The affine hull is $p$ plus the space spanned by the differences of all the points from $p$. The affine hull of the empty set is taken to be empty. Since $L_i'\subseteq L_i$, no new faces are introduced. Every original face lies in some facet $F$, and the point $p_F$ remains a common point after shrinking, so no original faces are lost either.

Conversely, if we only specify distinct points $p_F$ and take their affine hulls as above, we still have to check that the intersection for each minimal nonface is empty. Distinctness only ensures that there are enough points; it does not rule out extra intersections among their affine hulls.

For a face $S\in\Delta$, define
\[
\operatorname{lk}_\Delta S
=\{T\subseteq D\setminus S:S\cup T\in\Delta\}.
\]
In any nerve representation, $L_S=\bigcap_{i\in S}L_i$ is nonempty. Use this intersection as the new ambient space and take $L_j\cap L_S$ for $j\notin S$. The new solution sets indexed by $T\subseteq D\setminus S$ has a common point if and only if the original sets indexed by $S\cup T$ have a common point. This gives a nerve representation of the link. Even if a new solution set is empty, retain its index.

In the original ambient space of dimension $a$, set $c=a-\dim L_S$, the codimension of $L_S$. By Theorem~\ref{res1-19.3},
\begin{equation}\label{eq:19.8}
a+1\ \ge\ c+\mu_k(\operatorname{lk}_\Delta S).
\end{equation}
In particular, if $i$ is a vertex and some facet does not contain $i$, then by \eqref{eq:19.6}, the subspace $L_i$ cannot be the whole space. Applying the preceding inequality to a minimum-dimensional representation gives
\[
\mu_k(\Delta)\ge1+\mu_k(\operatorname{lk}_\Delta i).
\]
If $i$ belongs to every facet, it can be added to every face that does not contain it. In this case, we can take a representation of the deletion of $i$ and add the whole ambient space for the deleted index. Conversely, restricting any representation to $D\setminus\{i\}$ gives a representation of the deletion in the same ambient space, so $\mu_k(\Delta)=\mu_k(\Delta|_{D\setminus\{i\}})$.

As a first application, in the four-cycle the link of vertex $1$ consists of two isolated vertices $2,4$, with $3$ retained as an index but not a vertex. A zero-dimensional space cannot contain two distinct points, but one dimension suffices. Thus the link has $\mu_k$ equal to two, and the original complex has minimum representation dimension at least three. Section~\ref{s:19.1} attains this lower bound.

Let $B$ be a minimal nonface. Choose a realization. Since $B$ is not a face, we can choose $v_i\in N_i$ such that
\[
t=\sum_{i\in B}v_i .
\]
Every summand is nonzero, since otherwise deleting its index from $B$ would still allow us to obtain $t$. Moreover, these vectors are linearly independent. If $\sum c_iv_i=0$ and $c_j\ne0$, subtract $c_j^{-1}$ times the relation from the original decomposition to obtain
\[
t=\sum_{i\in B\setminus\{j\}}(1-c_i/c_j)v_i .
\]
This makes $B\setminus\{j\}$ a nonface as well, a contradiction. Hence
\begin{equation}\label{eq:19.9}
\mu_k(\Delta)\ge |B| .
\end{equation}
In affine terms, this says that from any family of affine subspaces in $k^a$ with no common point, one can select at most $a+1$ members that already have no common point. The proof uses only minimality and the elimination of one vector. It also applies when a solution set is empty, in which case a single index suffices.

If $\dim G=|B|$, any decomposition chosen above gives a basis of $G$. For each $j\in B$, the subspace $N_\Sigma(B\setminus\{j\})$ contains the other $|B|-1$ basis vectors but does not contain $t$, so it must be the hyperplane spanned by those basis vectors. Thus for $i\in B$, the subspace $N_i$ is contained in the intersection of the hyperplanes for $j\in B\setminus\{i\}$, which is $kv_i$. Since $v_i\in N_i$, we have $N_i=kv_i$. When $|B|=1$, the conclusion follows directly.

Thus equality in \eqref{eq:19.9} requires every kernel indexed by an element of a minimal nonface of maximum cardinality to be one-dimensional. A kernel shared by different minimal nonfaces of maximum cardinality must satisfy the basis conditions imposed by each of them simultaneously.

Minimal nonfaces record only the first failures under inclusion. The paired indices in Section~\ref{s:18.11} show that cohomology can occur in arbitrarily high degrees even when every minimal nonface has two elements. To use these degrees, we first prove a vanishing result for general kernels of observation maps.

\begin{lemma}\label{res3-19.4}
If $\dim_k G=d$, the set $I$ is a nonempty finite index set, and $N_i\le G$ for each $i\in I$, write $\mathcal N=(N_i)_{i\in I}$ and let $C_I^\bullet(\mathcal N)$ be the kernel complex with a summand $\sum_{i\in S}N_i$ in degree $|S|-1$ for each nonempty $S\subseteq I$ and the alternating inclusion differential. Then
\begin{equation}\label{eq:19.10}
H^q C_I^\bullet(\mathcal N)=0\qquad(q\ge d).
\end{equation}
\end{lemma}

\begin{proof}
We induct on $|I|$. The assertion holds if all $N_i=0$, in particular if $d=0$. For $|I|=1$ the only term is $N_i$ in degree zero.

Suppose $|I|\ge2$ and choose $N_i\ne0$. Let $J=I\setminus\{i\}$ and $\mathcal L_i=((N_j+N_i)/N_i)_{j\in J}$. By~\cite[Eq.~(4.2)]{GIII} the sequence
\[
H^{q-1}(\mathcal L_i)\longrightarrow H^q C_I^\bullet(\mathcal N)
\longrightarrow H^q C_J^\bullet(\mathcal N)
\]
is exact. For $q\ge d$ we have
$$
q-1\ge d-1\ge d-\dim N_i=\dim(G/N_i).
$$
Both end terms vanish by induction on $|J|=|I|-1$, so the middle term vanishes.
\end{proof}

We deliberately chose a nonzero kernel. Deleting only a zero kernel would leave the ambient dimension on the left unchanged, so the induction would not cover the term with $q=d$. The proof also shows that adding zero kernels requires no further hypothesis.

\begin{theorem}\label{res1-19.5}
If $\mathcal F$ is the family of facets, then
\begin{equation}\label{eq:19.11}
1+\operatorname{reg} k[\Delta]\le\mu_k(\Delta)\le|\mathcal F|.
\end{equation}
\end{theorem}

\begin{proof}
For a realization of dimension $d$, every index set $W\sqcup\{*\}$ is nonempty. By Lemma~\ref{res3-19.4} and \eqref{eq:18.7},
$$
\operatorname{reg}k[\Delta]
=\max\{q:H^q C_W^\bullet(t)\ne0\text{ for some }W\subseteq D\}\le d-1.
$$
Take $d=\mu_k(\Delta)$ for the lower bound. The realization in \eqref{eq:18.4} gives the upper bound.
\end{proof}

By Proposition~\ref{res0-18.4}, each minimal nonface $B$ gives a nonzero group $H^{|B|-1}C_B^\bullet(t)$, so the lower bound subsumes \eqref{eq:19.9}. It can also detect higher-degree classes arising from many minimal nonfaces together. For the complex from Section~\ref{s:18.11}, namely $\Delta_h$, equation \eqref{eq:18.8} and Section~\ref{s:18.11} give
\[
h+1\le\mu_k(\Delta_h)\le h+1 .
\]
In the affine space $k^h$, this minimum-dimensional realization takes, for each coordinate, the two parallel hyperplanes $x_i=0$ and $x_i=1$. If both are selected, there is no solution. If at most one is selected for each coordinate, the coordinates can be assigned independently. Its $2^h$ facets correspond to all points whose coordinates lie in $\{0,1\}$.

The six-vertex example gives different information. By Section~\ref{s:18.11}, the lower bound is four in characteristic two and three in every other characteristic. Different lower bounds alone do not imply different minimum dimensions. To compare the minima over two fields, we still need suitable upper bounds from explicit realizations or stronger lower bounds from further constraints.

\subsection{Joins, skeleta, and finite fields}\label{s:19.12}

Suppose that $\Delta_1,\Delta_2$ have disjoint ground sets $D_1,D_2$. Define their join by
\[
\Delta_1*\Delta_2=\{T_1\cup T_2:T_1\in\Delta_1,\ T_2\in\Delta_2\}.
\]
An asterisk between two complexes denotes their join, while $*$ in the index set still marks the fixed observation. Given affine representations in $k^{a_1}$ and $k^{a_2}$, impose the first family's equations only on the first block of coordinates in $k^{a_1}\times k^{a_2}$ and the second family's equations only on the second block. For each choice of indices, the common solution set is the product of the two common solution sets. Taking minimum-dimensional affine representations of the factors and using $a_k=\mu_k-1$ gives
\[
\mu_k(\Delta_1*\Delta_2)
\le\mu_k(\Delta_1)+\mu_k(\Delta_2)-1 .
\]
In linear coordinates the two targets share one dimension. Take the images of both families in
$$
G=(G_1\oplus G_2)/k(t_1,-t_2),\qquad t=[(t_1,0)]=[(0,t_2)] .
$$
For faces $S_i$ choose $\lambda_i$ vanishing on the corresponding kernel sum with $\lambda_i(t_i)=1$. Then $\lambda_1(t_1)+\lambda_2(-t_2)=0$, so the sum descends and separates $t$ from the selected kernels. A nonface in either factor already expresses $t$ in their sum.

Order the indices with the first group first. For $W_i\subseteq D_i$, the same face-by-face correspondence as in Section~\ref{s:18.11} gives the following cochain isomorphism: the degree of $T_1\cup T_2$ is $|T_1|+|T_2|$, and adding an index in the second factor gives the tensor-product sign $(-1)^{|T_1|}$.
\[
D_{W_1\cup W_2}^\bullet(\Delta_1*\Delta_2)
\simeq D_{W_1}^\bullet(\Delta_1)\otimes D_{W_2}^\bullet(\Delta_2).
\]
Over $k$, split each cochain space as $B^q\oplus H^q\oplus L^q$, where $B^q$ consists of boundaries and $B^q\oplus H^q$ of cocycles. The pairs $d:L^q\xrightarrow{\sim}B^{q+1}$ are contractible, also after tensoring. For $D_i=D_{W_i}^\bullet(\Delta_i)$ this leaves
$$
H^q(D_1\otimes D_2)\simeq\bigoplus_{a+b=q}H^a(D_1)\otimes H^b(D_2).
$$
An acyclic factor gives zero. Otherwise the highest degrees add. Since the two maxima in \eqref{eq:18.7} can be attained simultaneously,
$$
\operatorname{reg}k[\Delta_1*\Delta_2]=\operatorname{reg}k[\Delta_1]+\operatorname{reg}k[\Delta_2].
$$
If both factors attain the lower bound in \eqref{eq:19.11}, the dimension bound for the join is an equality.

Take $|D|=n$ and $0\le s<n$, and write
\[
\Delta_{n,s}=\{T\subseteq D:|T|\le s\}.
\]
Every $s+1$-element set is a minimal nonface, so $\mu_k\ge s+1$. If $k$ contains $n$ distinct scalars $a_i$, the construction below attains equality.

When $s=0$, all singletons are missing. Take $G=k$, $t=1$, and $N_i=k$ for every index. Suppose $s\ge1$. In $G=k^{s+1}$, set
\[
v_i=(1,a_i,\ldots,a_i^s)^{\mathsf T},\qquad
N_i=kv_i,\qquad t=(0,\ldots,0,1)^{\mathsf T}.
\]
Choose any $m\le s+1$ distinct indices and take the first $m$ rows of the corresponding columns. The transpose of the resulting matrix sends each polynomial of degree less than $m$ to its values at these $m$ points. If all the values are zero, dividing successively by each $x-a_i$ shows that the polynomial is divisible by a polynomial of degree $m$ and must therefore be zero. Hence the square matrix is invertible.

When $m\le s$, the first coordinates of $t$, through the $m$-th, are all zero. If these $m$ columns were to generate $t$, invertibility would force all the coefficients to be zero, a contradiction. When $m=s+1$, invertibility shows that these columns span all of $G$. Hence
\begin{equation}\label{eq:19.12}
\mu_k(\Delta_{n,s})=s+1\qquad (|k|\ge n).
\end{equation}
For $\lambda=(c_0,\ldots,c_{s-1},1)\in H_t$, the condition $\lambda(v_i)=0$ says that the monic polynomial $x^s+\sum_{r=0}^{s-1}c_rx^r$ vanishes at $a_i$. Thus the same proof can be read as an interpolation problem with prescribed roots.

Take $s=1$. The complex $\Delta_{n,1}$ consists of $n$ isolated vertices. A nerve representation requires $n$ nonempty, pairwise disjoint solution sets. Choosing one point from each solution set gives $n$ distinct points. Conversely, any $n$ distinct points themselves give the required representation. Thus, for $n\ge2$,
\[
\mu_{\mathbf F_Q}(\Delta_{n,1})=1+\lceil\log_Q n\rceil ,
\qquad \mu_k(\Delta_{n,1})=2\quad (|k|\ge n).
\]
For example, three isolated vertices over $\mathbf F_2$ require a two-dimensional affine space, in which we can take $(0,0),(1,0),(0,1)$. Over $\mathbf F_4$, an affine line suffices. The two fields have the same characteristic, and for every nonempty $W\subseteq D$ the reduced cohomology dimensions of $\Delta_{n,1}|_W$ agree over the two fields: in both cases, only degree zero can contribute, with dimension $|W|-1$. The difference is whether three points fit in the same affine line.

If $s=2$, the facets are all two-element sets. By \eqref{eq:19.7},
\[
\mu_{\mathbf F_Q}(\Delta_{n,2})\ge
1+\left\lceil\log_Q\binom n2\right\rceil\qquad(n\ge3).
\]
For fixed $Q$, the displayed lower bound grows without bound as $n$ increases, whereas the minimum representation dimension over an infinite field of the same characteristic is always three by \eqref{eq:19.12}.

Extending the field from $k$ to $K$ always gives $\mu_K\le\mu_k$. In a fixed basis, for each subset of indices, arrange the generating vectors of the selected kernels as columns of a matrix. Whether $t$ lies in its image is determined by comparing the ranks before and after adjoining the coordinate column of $t$. Nonzero minors remain nonzero and zero minors remain zero after the field extension, so the original realization remains valid after extension of scalars. The reverse inequality can fail, as the example of three isolated vertices already shows.

\subsection{Dimension and cohomological degrees of flag complexes}\label{s:19.15}

Here even the field is fixed. Take $2n$ indices $a_1,\ldots,a_n,b_1,\ldots,b_n$, with $n\ge1$. Declare the minimal nonfaces to be exactly $\{a_i,b_j\}$ with $i\le j$. Denote the resulting complex by $\Lambda_n$. First list its facets:
\begin{equation}\label{eq:19.13}
F_s=\{b_1,\ldots,b_s,a_{s+1},\ldots,a_n\},\qquad 0\le s\le n .
\end{equation}
In each $F_s$, every $a$ subscript is greater than every $b$ subscript, so it is a face. Adding an omitted $a_i$ immediately creates a nonface with $b_i$, which is already present. The same holds if we add an omitted $b_i$. Conversely, given any face, if it contains any $b$, take the largest such subscript $s$; otherwise, take $s=0$. Every $a_i$ in the face satisfies $i>s$, so the face is contained in $F_s$.

When $n=3$, we obtain, in order,
\[
a_1a_2a_3,\qquad b_1a_2a_3,\qquad b_1b_2a_3,\qquad b_1b_2b_3 .
\]
To pass from one facet to the next, we replace just one $a$ by the $b$ with the same subscript. Consecutive facets have large intersections, so one might expect to reuse these intersections in a low-dimensional space. What matters, however, is how the intersections change along this sequence.

The number of facets already gives $\mu_k(\Lambda_n)\le n+1$.

In any affine representation, follow Section~\ref{s:19.7} and choose for each $F_s$ a point $p_s$. When $s<i$, we have $p_s\in L_{a_i}$. When $s\ge i$, we have $p_s\in L_{b_i}$. Since $\{a_i,b_i\}$ is a nonface, these two affine subspaces are disjoint. Thus
\[
\operatorname{aff}\{p_0,\ldots,p_{i-1}\}
\ \subseteq L_{a_i},\qquad p_i\notin L_{a_i}.
\]
In particular, $p_i$ does not lie in the affine hull of the preceding points. Starting with $p_0$, each newly added point increases the dimension of the affine hull by one. Indeed, if $p_i-p_0$ were a linear combination of the preceding difference vectors, rearranging would express $p_i$ as a combination of the preceding points with coefficients summing to one, contradicting the preceding display. Hence $p_1-p_0,\ldots,p_n-p_0$ are linearly independent.

The ambient affine space has dimension at least $n$. By \eqref{eq:19.4} and the upper bound above,
\begin{equation}\label{eq:19.14}
\mu_k(\Lambda_n)=n+1\qquad\text{for every field }k .
\end{equation}
We can also give an $n$-dimensional affine representation directly. In coordinates $x_1,\ldots,x_n$, define $L_{a_i}$ by the equations $x_i=\cdots=x_n=0$ and $L_{b_j}$ by the equations $x_1=\cdots=x_j=1$. If $i\le j$, these two conditions conflict at $x_i$. If every selected $a$ index is greater than every selected $b$ index, set the first $s$ coordinates to one and the rest to zero, where $s$ is the largest selected $b$ subscript, or $0$ if none is selected. This satisfies all the conditions simultaneously.

Here $p_s$ can be taken to be the point whose first $s$ coordinates are one and whose remaining coordinates are zero. The successive differences of consecutive points give the standard basis in order.

Take any $W$, set $A_s=F_s\cap W$, and let $K_s$ denote the union of $2^{A_0},\ldots,2^{A_s}$. Among the indices retained in $W$, each $b_j$ is present from step $j$ onward, whereas each $a_i$ is present only before step $i$. Thus for $r<s$ we have $A_r\cap A_s\subseteq A_{s-1}\cap A_s$, so
\[
K_{s-1}\cap 2^{A_s}=2^{A_{s-1}\cap A_s}.
\]
The right-hand side may consist only of the empty face. To see that this attachment creates no reduced cohomology in positive degrees, set $X=K_{s-1}$ and $Y=2^{A_s}$. The restriction maps and the difference of restrictions give the short exact sequence
\[
0\to\widetilde C^\bullet(X\cup Y)\to
\widetilde C^\bullet(X)\oplus\widetilde C^\bullet(Y)
\to\widetilde C^\bullet(X\cap Y)\to0 .
\]
Compatible cochains glue, and extension by zero in the first summand proves surjectivity on the right. On the empty face the maps are the diagonal and the difference. For $p>0$, the simplices $Y$ and $X\cap Y$ give the exact segment
$$
0=\widetilde H^{p-1}(X\cap Y)\longrightarrow\widetilde H^p(X\cup Y)
\longrightarrow\widetilde H^p(X)\oplus\widetilde H^p(Y)=\widetilde H^p(X)\oplus0 .
$$
This holds even if $X\cap Y=\{\varnothing\}$. Starting with the simplex $K_0$, induction gives $\widetilde H^p(K_n)=0$ for $K_n=\Lambda_n|_W$.

But the induced subcomplex on $\{a_1,b_1\}$ consists of two isolated vertices, and its nonzero reduced degree-zero cohomology contributes degree one after reindexing by face cardinality. Hence $\operatorname{reg}k[\Lambda_n]=1$. The lower bound in \eqref{eq:19.11} is always two, whereas the actual minimum is $n+1$. This is consistent with Proposition~\ref{res0-18.4}: the information is lost when only the highest degree is retained.

For the quadrilateral, one dimension can be saved because the values of every affine function at the four points satisfy \eqref{eq:19.5}. Here, by contrast, there is no nontrivial affine relation among the marked points.

\section{Rank of the horizontal concatenation and the common left kernel}\label{s:20.1}

As in Section~\ref{s:18.1}, we use the ground set $D$, the family of facets $\mathcal F$, and the family of minimal nonfaces $\mathcal B_\Delta$. Write $f=|\mathcal F|$. In this section we assume $\Delta\ne2^D$, so $\mathcal B_\Delta$ is nonempty. For the full simplex, Section~\ref{s:19.1} already gives $\mu_k=1$. In that case the matrices below would have no columns and hence rank zero, so we must set it aside at the outset.

For each index $i\in D$, take a matrix $P_i\in k^{\mathcal F\times\mathcal B_\Delta}$ with rows indexed by $F\in\mathcal F$ and columns indexed by $B\in\mathcal B_\Delta$. Require
\begin{equation}\label{eq:20.1}
P_i(F,B)=0\quad(i\notin B\setminus F),\qquad
\sum_{i\in D}P_i(F,B)=1\quad(\text{for every }F,B).
\end{equation}
A family of matrices satisfying \eqref{eq:20.1} is called a feasible family of matrices. Since no nonface can be contained in a face, $B\setminus F$ is always nonempty. For each pair, choose any one allowed position, put a one there, and put zeros elsewhere. This gives a feasible family of matrices. More generally, scalars may be assigned to several allowed positions, subject only to the constraint on their sum.

Write $p_i^B$ for the column of $P_i$ indexed by $B$. Denote the horizontal and vertical concatenations of these matrices, respectively, by
\[
P_{\mathrm h}=[\,P_{i_1}\ \cdots\ P_{i_n}\,],\qquad
P_{\mathrm v}=\begin{bmatrix}P_{i_1}\\ \vdots\\ P_{i_n}\end{bmatrix},
\quad D=\{i_1,\ldots,i_n\}.
\]
The columns of the former all lie in $k^{\mathcal F}$. For each fixed $B$, we have $\sum_i p_i^B=\mathbf1$, where $\mathbf1$ is the all-ones column. In particular, the column space of the horizontal concatenation contains $\mathbf1$.

Take a realization satisfying \eqref{eq:19.1}. Since $F$ is a face, \eqref{eq:19.2} ensures that we can choose $\lambda_F\in G^*$ such that
\[
\lambda_F(t)=1,\qquad \lambda_F(N_\Sigma(F))=0 .
\]
For each minimal nonface $B$, use $t\in N_\Sigma(B)$ to choose a decomposition $t=\sum_{i\in B}v_{B,i}$, where $v_{B,i}\in N_i$. For $i\notin B$, set $v_{B,i}=0$. Define
\begin{equation}\label{eq:20.2}
P_i(F,B)=\lambda_F(v_{B,i}).
\end{equation}
If $i\notin B$, the vector being evaluated is zero. If $i\in F$, the functional vanishes on all of $N_i$. Summing over $i$ gives $\lambda_F(t)=1$. Thus the family of matrices is feasible.

The key is that the functional for a fixed $F$ is used for all $B$, and the decomposition for a fixed $B$ is used for all $F$. Define
\[
E:G\longrightarrow k^{\mathcal F},\qquad
v\longmapsto(\lambda_F(v))_{F\in\mathcal F}.
\]
Then $p_i^B=E(v_{B,i})$. All columns lie in $E(G)$, and the columns in block $i$ lie in $E(N_i)$. Therefore
\begin{equation}\label{eq:20.3}
\operatorname{rank}P_{\mathrm h}\le\dim G,\qquad
\operatorname{rank}P_i\le\dim N_i .
\end{equation}
The map $E$ may have a nontrivial kernel, and the chosen decompositions may use only part of each $N_i$.

\begin{theorem}\label{res1-20.1}
Suppose $\Delta\ne 2^D$. Taking the minimum over all families of matrices over the field $k$ satisfying~\eqref{eq:20.1}, we have
\begin{equation}\label{eq:20.4}
\boxed{\ \mu_k(\Delta)=\min\operatorname{rank}P_{\mathrm h}.\ }
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{eq:20.3}, $\min\operatorname{rank}P_{\mathrm h}\le\mu_k(\Delta)$. Conversely, for any family satisfying \eqref{eq:20.1}, let
\[
G=\operatorname{im}P_{\mathrm h},\qquad
N_i=\operatorname{im}P_i,\qquad t=\mathbf1 .
\]
Each $N_i$ lies in $G$. Since $\mathcal B_\Delta\ne\varnothing$, we have $t=\sum_{i\in B}p_i^B\in G$ for any $B\in\mathcal B_\Delta$, and $t\ne0$ since $\mathcal F\ne\varnothing$.

If $T\subseteq F\in\mathcal F$, row $F$ of $P_i$ is zero for every $i\in T$. Thus every vector in $N_\Sigma(T)$ has $F$-coordinate zero, whereas $t_F=1$. If $T\notin\Delta$, choose $B\in\mathcal B_\Delta$ with $B\subseteq T$. Then
\[
t=\sum_{i\in B}p_i^B\in N_\Sigma(B)\subseteq N_\Sigma(T).
\]
This realization gives $\mu_k(\Delta)\le\dim G=\operatorname{rank}P_{\mathrm h}$.
\end{proof}

Both this construction and the one in \eqref{eq:18.4} take place in $k^{\mathcal F}$. In that construction, the kernel indexed by $i$ consists of all vectors whose coordinates are zero at the facets containing $i$; here we retain only the span of selected columns. Shrinking the kernels does not destroy any face. To keep nonfaces from becoming faces, we have retained, for each minimal nonface, a specific decomposition of the target vector.

\begin{example}[Matrices for the quadrilateral]

Consider the realization in Section~\ref{s:19.1}. The rows are $12,23,34,14$, in that order, and the minimal nonfaces are $13,24$. For each facet, exactly one vertex from each pair of opposite vertices lies outside it. Thus each $B\setminus F$ is a singleton, and \eqref{eq:20.1} forces every nonzero entry to be one.

Omit the identically zero columns and put the two columns corresponding to $13$ first, followed by the two corresponding to $24$. Neither omitting zero columns nor permuting the remaining columns changes the rank. We obtain
\[
\begin{array}{c|cc|cc}
&p_1^{13}&p_3^{13}&p_2^{24}&p_4^{24}\\ \hline
12&0&1&0&1\\
23&1&0&0&1\\
34&1&0&1&0\\
14&0&1&1&0
\end{array}
\]
The sum of the first two columns and the sum of the last two columns both equal $\mathbf1$. The first three columns are linearly independent: in any linear combination of these columns equal to zero, the first and second rows force the second and first coefficients to vanish, respectively, and the third row then forces the third coefficient to vanish. Thus the rank is three. Writing $R_{ab}$ for the row indexed by the edge $ab$, the unique relation among the four rows, up to a nonzero scalar, is
\[
R_{12}-R_{23}+R_{34}-R_{14}=0.
\]
This is exactly \eqref{eq:19.5}. For example, $p_1^{13}$ gives the values of $x$ at the four points, and $p_3^{13}$ gives the values of $1-x$ at those points. Hence $p_1^{13}+p_3^{13}=\mathbf1$.

Similarly, for the facets $F_s$ in \eqref{eq:19.13} and the minimal nonface $B_i=\{a_i,b_i\}$, the set $B_i\setminus F_s$ is $\{b_i\}$ if $s<i$ and $\{a_i\}$ if $s\ge i$. Thus \eqref{eq:20.1} forces the entry of $p_{a_i}^{B_i}$ in row $F_s$ to be $\mathbf1_{\{s\ge i\}}$. Together with $\mathbf1$, these give $n+1$ linearly independent vectors in the column space: row $F_0$ gives the coefficient of $\mathbf1$, and successive row differences give the other coefficients. This gives another proof of \eqref{eq:19.14} from the matrix.

\end{example}

\subsection{Block ranks and dual representations}\label{s:20.5}

Define $\sigma_k(\Delta)$ by minimizing, over all realizations satisfying \eqref{eq:19.1}, the sum $\sum_{i\in D}\dim N_i$. This sum excludes the additional fixed kernel $kt$. By \eqref{eq:20.3}, the rank of each block is at most the dimension of the corresponding kernel. The reverse construction in Theorem~\ref{res1-20.1} takes the column space of each block, so, with the minimum taken over all feasible families of matrices,
\begin{equation}\label{eq:20.5}
\sigma_k(\Delta)=\min\sum_{i\in D}\operatorname{rank}P_i .
\end{equation}
The same argument gives a finer criterion. Given nonnegative integers $m,b_i$, there is a realization with $\dim G\le m$ and $\dim N_i\le b_i$ for every $i\in D$ if and only if there is a single family of matrices satisfying \eqref{eq:20.1} for which
\[
\operatorname{rank}P_{\mathrm h}\le m,\qquad
\operatorname{rank}P_i\le b_i\quad(i\in D).
\]
The requirement of a ``single family'' is essential. Finding the minima separately does not guarantee a set of columns that attains them all simultaneously.

In the quadrilateral, each block has exactly one nonzero column, so $\sigma_k=4$, whereas $\mu_k=3$. More generally, in Section~\ref{s:18.11} all the indices in the $h$ pairs occur in minimal nonfaces. Each kernel must therefore be nonzero, so $\sigma_k\ge2h$. In the realization in \eqref{eq:18.8}, every kernel is a line, so $\sigma_k=2h$, whereas $\mu_k=h+1$.

Choose a basis for each $N_i$ and label its basis vectors by $i$. Given $T$, test whether the vectors whose labels lie in $T$ span the target vector $t$. This gives a monotone span program that recognizes nonfaces. After removing redundant vectors from each group, minimizing the total number of vectors gives \eqref{eq:20.5}, and minimizing the common ambient dimension gives \eqref{eq:20.4}.

Define the Alexander dual on the same ground set by
\[
\Delta^\vee=\{S\subseteq D:D\setminus S\notin\Delta\}.
\]
Since $D$ is not a face of the original complex, the dual contains the empty face. The original complex contains the empty face, so $D$ is not a face of the dual. If $S$ satisfies the defining condition, shrinking $S$ enlarges its complement, which remains a nonface. Taking the dual again recovers $\Delta$.

Taking complements reverses inclusion. The facets of the dual are thus $D\setminus B$, where $B\in\mathcal B_\Delta$, and its minimal nonfaces are $D\setminus F$, where $F\in\mathcal F$. For these new row and column indices, the set of labels at which a nonzero entry is allowed is
\[
(D\setminus F)\setminus(D\setminus B)=B\setminus F .
\]
Thus, after reindexing the rows and columns by complements, transposing each block gives a bijection between the feasible matrix families on the two sides. Horizontally concatenating the transposed blocks gives exactly $P_{\mathrm v}^{\mathsf T}$. By Theorem~\ref{res1-20.1} and \eqref{eq:20.5},
\begin{equation}\label{eq:20.6}
\mu_k(\Delta^\vee)=\min\operatorname{rank}P_{\mathrm v},
\qquad
\sigma_k(\Delta^\vee)=\sigma_k(\Delta).
\end{equation}
Transposing the blocks preserves their individual ranks. But transposing the horizontal concatenation gives a vertical concatenation of the transposed blocks, so rank invariance under transposition does not imply that the two values of $\mu_k$ are equal.

For example, for a complex of $n\ge3$ isolated vertices, a complement is a nonface exactly when it has at least two elements, so the dual is $\Delta_{n,n-2}$. When $|k|\ge n$, it follows from \eqref{eq:19.12} that the minimum representation dimensions of the original complex and its dual are two and $n-1$, respectively. The difference can be arbitrarily large even over a fixed infinite field.

The matrix transposition construction uses choices on each facet. Given just one realization, one can instead construct the dual directly from all decompositions of the target vector. Since $D$ is a nonface, $t$ lies in the sum of the kernels. Replace $G$ by that sum and set
\[
E_0=\bigoplus_{i\in D}N_i,\qquad
\pi:E_0\to G,\quad (v_i)\mapsto\sum_i v_i,\qquad
R=\pi^{-1}(kt).
\]
Each summand has its own copy in the direct sum. For $v\in R$, we can write uniquely $\pi(v)=\tau(v)t$. Then $\tau\in R^*$, and the surjectivity of $\pi$ implies $\tau\ne0$. If $\rho_i:R\to N_i$ is the coordinate projection, set $N_i^\vee=\operatorname{im}(\rho_i^*:N_i^*\to R^*)$.

Fix $S\subseteq D$. The functional $\tau$ can be written as a sum of coordinate functionals on $S$ if and only if it vanishes on every $v\in R$ satisfying $v_i=0$ for all $i\in S$. Necessity follows by direct substitution. For sufficiency, assign $\tau(v)$ to the projection of $v$ in $\bigoplus_{i\in S}N_i$. This is well defined because $\tau$ vanishes on the kernel of the projection. Extend the induced functional to the entire direct sum.

If there is such a vector $v$ with $\tau(v)\ne0$, divide it by $\tau(v)$ to obtain, on $D\setminus S$, a decomposition of $t$. Conversely, any such decomposition gives $\tau(v)=1$. Thus
\[
\tau\notin\sum_{i\in S}N_i^\vee
\ \Longleftrightarrow\ t\in N_\Sigma(D\setminus S)
\ \Longleftrightarrow\ S\in\Delta^\vee .
\]
Thus $R^*$, with target vector $\tau$ and indexed subspaces $N_i^\vee$, realizes $\Delta^\vee$. Since $R/\ker\pi\simeq kt$, we have $\dim R^*=1+\sum_i\dim N_i-\dim G$. Choose a realization attaining $\sigma_k$, and restrict $G$ to the sum of the kernels as above. Since $\mu_k(\Delta^\vee)\le\dim R^*$ and $\dim G\ge\mu_k(\Delta)$, we obtain
\begin{equation}\label{eq:20.7}
\sigma_k(\Delta)\ge \mu_k(\Delta)+\mu_k(\Delta^\vee)-1 .
\end{equation}
The construction replaces the target $t$ by its coefficient functional $\tau$ and translates the membership tests by taking complements of the index sets. No duality functor on a derived category is used.

\subsection{Support criterion for a single relation}\label{s:20.8}

By \eqref{eq:20.4}, $\mu_k<f$ holds if and only if there is a feasible family of matrices for which the $f$ rows of $P_{\mathrm h}$ satisfy a nonzero relation. Write the relation coefficients as $h=(h_F)_{F\in\mathcal F}$. They must satisfy
\begin{equation}\label{eq:20.8}
\sum_F h_F P_i(F,B)=0\qquad(i\in D,\ B\in\mathcal B_\Delta).
\end{equation}
For fixed $B$, summing over $i$ and using \eqref{eq:20.1} gives $\sum_F h_F=0$. A zero total is not enough, however: some rows may have no column to which they can both contribute.

Let $\mathcal S=\{F:h_F\ne0\}$ and write $\mathcal U_i=\{F\in\mathcal F:i\notin F\}$. Given $B$, define a graph on the vertex set $\mathcal S$, denoted by $\Gamma_B(\mathcal S)$. Two distinct facets $F,F'$ are adjacent if and only if there exists $i\in B$ such that $i\notin F$ and $i\notin F'$. That is, for each $i\in B$, join every pair of distinct vertices in $\mathcal S\cap\mathcal U_i$ by an edge.

The vertices of the graph are facets, and the graph depends on the minimal nonface $B$ under consideration. For $i\in B$, the support of the column $p_i^B$ after weighting by the row coefficients is contained in the clique on $\mathcal S\cap\mathcal U_i$. When \eqref{eq:20.8} requires the weighted sum of that column to be zero, the weighted entries can cancel only within this subgraph.

The subgraphs used by different columns can overlap. Moving from one subgraph to another through their overlaps reaches exactly one connected component.

\begin{theorem}\label{res1-20.2}
Fix $0\ne h\in k^{\mathcal F}$ with support $\mathcal S$. There exists a family of matrices satisfying \eqref{eq:20.1} and $P_{\mathrm h}^{\mathsf T}h=0$ if and only if
\begin{equation}\label{eq:20.9}
\sum_{F\in C}h_F=0
\quad\text{for every }B\in\mathcal B_\Delta
\text{ and, in }\Gamma_B(\mathcal S)\text{, for every connected component }C .
\end{equation}
Thus at least one dimension can be saved if and only if there is a nonempty support with weights that are nonzero throughout the support and satisfy \eqref{eq:20.9}.
\end{theorem}

\begin{proof}
Fix $B$. For $i\in B$ let $z_i(F)=h_FP_i(F,B)$ on $\mathcal S$. By \eqref{eq:20.8} each $z_i$ has coordinate sum zero. The row sums give
\begin{equation}\label{eq:20.10}
\sum_{i\in B}z_i=h|_{\mathcal S}.
\end{equation}
Since $\operatorname{supp}z_i$ lies in the clique $\mathcal S\cap\mathcal U_i$, each component $C$ satisfies
$$
\sum_{F\in C}h_F=\sum_{i\in B}\sum_{F\in C}z_i(F)=0 .
$$

Conversely, assume \eqref{eq:20.9}. Choose a root $F_0$ in each component $C$. The sum condition gives
\[
h|_C=\sum_{F\in C\setminus\{F_0\}}h_F(e_F-e_{F_0}).
\]
For an isolated vertex this sum is empty. Along a path $F=F^{(0)},\ldots,F^{(a)}=F_0$ we have
$$
e_F-e_{F_0}=\sum_{j=1}^a(e_{F^{(j-1)}}-e_{F^{(j)}}).
$$
For each edge $FF'$ choose $i\in B\setminus(F\cup F')$. Let $z_i$ be the sum of the terms assigned to $i$, including their coefficients, or zero if there are none. This gives \eqref{eq:20.10} with $\operatorname{supp}z_i\subseteq\mathcal S\cap\mathcal U_i$ and $\sum_{F\in\mathcal S}z_i(F)=0$.

For $F\notin\mathcal S$ choose $i_F\in B\setminus F$. On $B$ define
$$
P_i(F,B)=
\begin{cases}
z_i(F)/h_F,&F\in\mathcal S,\\
\mathbf1_{\{i_F\}}(i),&F\notin\mathcal S .
\end{cases}
$$
The row sums are one by \eqref{eq:20.10} and the choice of $i_F$. For each $i\in B$,
$$
\sum_{F\in\mathcal F}h_FP_i(F,B)=\sum_{F\in\mathcal S}z_i(F)=0 .
$$
Take $p_i^B=0$ for $i\notin B$. Different blocks use disjoint columns, so we can make these choices for every $B$ with the same $h$.
\end{proof}

Consider the three-vertex path $F_1,F_2,F_3$. If the weights are $(u,v,-u-v)$ and all three are nonzero, the weight vector can be written using the two edge differences as
\[
u(e_{F_1}-e_{F_2})+(u+v)(e_{F_2}-e_{F_3}).
\]
If the two edges are supplied by the respective indices $i,j$, put the two terms into $z_i,z_j$, respectively. After dividing the middle row by $v$, its two entries are $-u/v$ and $(u+v)/v$, which sum to one. This calculation also shows that if the middle weight becomes zero, the middle vertex can no longer be used to pass edge differences along the path.

Take three isolated vertices, with the facets $F_1,F_2,F_3$ given by the three singletons, respectively. For $B=\{1,2\}$, the allowed positions in the three rows are $\{2\},\{1\},\{1,2\}$, respectively. On all three rows, the graph is the path $F_1,F_3,F_2$. For each of the other two minimal nonfaces, the graph is also a path.

Over the two-element field, the coordinates of $(1,1,0)$ sum to zero. If we checked only the full graphs, the graph for each minimal nonface would be connected, and we might mistakenly conclude that this relation can hold among the three rows. But on the actual support $\{F_1,F_2\}$, the two vertices in the graph for $B=\{1,2\}$ are not adjacent. Each forms an isolated component of weight one, so \eqref{eq:20.9} fails.

The matrix gives the same conclusion directly. In column $p_2^{\{1,2\}}$, the first entry is forced to be one and the second is forced to be zero, while the third is multiplied by zero regardless of its value. The weighted sum therefore cannot be zero.

Over $\mathbf F_2$, every nonzero weight is one. We therefore need only find a nonempty $\mathcal S$ such that every connected component of the graph for each $B$ has an even number of vertices. Here a nonempty support of even size among the three vertices can only have two vertices, and the minimal nonface consisting of the same two labels makes the two support vertices isolated in its graph. Thus $\mu_{\mathbf F_2}=3$, in agreement with Section~\ref{s:19.12}.

If $k$ has at least three elements, choose $c\ne0,-1$. The three entries of $(1,c,-1-c)$ are then all nonzero and sum to zero. All three full graphs are connected, so one dimension can be saved. A two-element minimal nonface gives the lower bound $\mu_k\ge2$, so the one-dimensional reduction gives $\mu_k=2$. Thus the same graphs can give different results over different fields already at the step where all weights are required to be nonzero.

For the current row set $\mathcal S$, regard \eqref{eq:20.9} as a system of homogeneous linear equations in $k^{\mathcal S}$, allowing zero coordinates for now, and denote its solution space by $Z_{\mathcal S}$. Start with $\mathcal S=\mathcal F$. At each step, delete all rows whose coordinates vanish identically on $Z_{\mathcal S}$, then rebuild the graphs and recompute the solution space on the remaining rows. Repeat until no row is deleted.

First, no row is deleted in error. If a feasible relation has actual support $\mathcal S'\subseteq\mathcal S$, vertices connected in a graph on $\mathcal S'$ remain connected after more vertices are added. Thus the intersection of each component of the larger graph with $\mathcal S'$ is a union of whole components of the smaller graph. Extending the original relation by zeros leaves its sum on each component of the larger graph equal to zero, so the extended relation belongs to $Z_{\mathcal S}$. All its nonzero coordinates are therefore retained.

Each deletion step removes at least one row, so the process stops after at most $f$ deletion steps. If the remaining set is empty, there is no feasible nonzero relation. If the process stops at a nonempty $\mathcal S$, every coordinate restricts to a nonzero linear form on $Z_{\mathcal S}$.

Let $z_1,\ldots,z_m$ be a basis of $Z_{\mathcal S}$. The coordinates are nonzero linear forms, so
$$
P(X)=\prod_{F\in\mathcal S}\left(\sum_{a=1}^m X_a z_a(F)\right)\ne0 .
$$
Over an infinite field some $x\in k^m$ satisfies $P(x)\ne0$. Indeed, specialize the first $m-1$ variables so a nonzero coefficient in the last variable remains nonzero, then avoid its finitely many roots. By induction this gives the required specialization. By Theorem~\ref{res1-20.2}, $\sum_a x_a z_a$ is the required relation.

For $k=\mathbf F_Q$ and $Q>f$, the excluded set has size
$$
|\{x:P(x)=0\}|\le|\mathcal S|Q^{m-1}\le f Q^{m-1}<Q^m .
$$
Over $\mathbf F_2$ the three-vertex example above has each coordinate nonzero somewhere but no solution with all three nonzero.

\subsection{Compatibility of multiple relations}\label{s:20.13}

Let $H\le k^{\mathcal F}$. If there is a single feasible family of matrices such that
\begin{equation}\label{eq:20.11}
H\subseteq\ker P_{\mathrm h}^{\mathsf T},
\end{equation}
then we call $H$ simultaneously realizable. By the rank--nullity formula,
\begin{equation}\label{eq:20.12}
\mu_k(\Delta)\le f-d
\quad\Longleftrightarrow\quad
\text{there exists a simultaneously realizable }d\text{-dimensional subspace }H .
\end{equation}
For a fixed matrix, it is enough to check a basis of $H$. The difficulty is that the matrix itself must now be found. Given a basis $h^{(1)},\ldots,h^{(d)}$, group the $d$ coefficients in each row and set
\[
w_F=(h_F^{(1)},\ldots,h_F^{(d)})^{\mathsf T}\in k^d .
\]
Under the constraints in \eqref{eq:20.1}, condition \eqref{eq:20.11} is equivalent to requiring the following for every $B$:
\begin{equation}\label{eq:20.13}
\sum_{F\in\mathcal F}P_i(F,B)w_F=0\quad(i\in B).
\end{equation}
The coefficients on the left are scalars, and the same scalar coefficients must make every coordinate of the vector sum vanish simultaneously. Applying Theorem~\ref{res1-20.2} separately to the projected weights $\phi(w_F)$ for each nonzero linear functional $\phi:k^d\to k$ allows the feasible matrix family to depend on $\phi$; the zero functional gives a relation satisfied by every feasible family.

We now construct a two-dimensional space $H$ in which every line is individually realizable, but $H$ is not simultaneously realizable.

Take $\Delta_{4,2}$, the complex on four vertices with all edges and no filled triangles. To make the allowed positions easier to identify, index each facet $F$ by its omitted edge $e=D\setminus F$. The minimal nonfaces are $B_j=D\setminus\{j\}$, so the allowed indices for row $e$ in this block are exactly $e\setminus\{j\}$.

Choose a basis of $k^2$, denoted by $a,b$, and assign weights to the six rows as follows:
\begin{equation}\label{eq:20.14}
w_{12}=w_{34}=a,\quad
w_{13}=w_{24}=b,\quad
w_{14}=w_{23}=-a-b.
\end{equation}
Reading each of the two coordinates across all six rows gives a vector of row coefficients. The two vectors are linearly independent because two of the rows have weights $a$ and $b$, respectively. Denote their span by $H$. The weights of all six rows sum to zero.

Take any nonzero linear functional $\phi$. The three numbers $\phi(a),\phi(b),-\phi(a)-\phi(b)$ sum to zero and are not all zero. Thus either exactly one is zero or all three are nonzero. In the first case the support is the four-cycle left after deleting two disjoint edges; in the second it consists of all six edges.

Fix $j$. In the graph $\Gamma_{B_j}$ on the support, two distinct row indices are adjacent if and only if their edges share an endpoint other than $j$. Deleting vertex $j$ from the four-cycle leaves a path of two edges, which are adjacent. Each of the two edges originally incident to $j$ connects back to this path through its other endpoint. With all six edges present, deleting $j$ leaves a triangle, and each of the other three edges connects back to it.

Thus the graph on the support is always connected. The weights sum to zero, and their sum remains zero after projection, so Theorem~\ref{res1-20.2} shows that every line in $H$ is realizable. This argument works in every characteristic.

Keep $B_j$ fixed and take any $i\ne j$. In the column indexed by $i$, only the three edges incident to vertex $i$ can have entries. The weights of these three edges are exactly $a,b,-a-b$; denote the corresponding entries by $x,y,z$. Equation \eqref{eq:20.13} gives
\[
xa+yb+z(-a-b)=(x-z)a+(y-z)b=0.
\]
Since $a,b$ are linearly independent, we must have $x=y=z$. One of the three edges is $ij$. In block $j$ it can be assigned only to $i$, so its entry there must be one. Thus all three entries in the same column are forced to be one.

Choose an edge $uv$ not incident to $j$. Applying the preceding conclusion to $u$ and $v$ forces both allowed entries in this row to be one. Their sum is $1+1$, whereas \eqref{eq:20.1} requires it to be one. Subtracting one from both sides gives $1=0$, a contradiction over any field. Thus $H$ is not simultaneously realizable.

Compare the two quantifiers. For each $\phi$, the edge differences used in the earlier construction may vary with $\phi$. Here, however, the distribution of edge $uv$ between its endpoints must be identical for both coordinates. The contradiction already occurs within a single block $B_j$, regardless of the choices in the other blocks.

This does not imply $\mu_k(\Delta_{4,2})>4$. If $|k|\ge4$, then \eqref{eq:19.12} gives $\mu_k=3$, so there is even a matrix with a three-dimensional row relation space. The argument here rules out only the plane specified in \eqref{eq:20.14}. To rule out a reduction of a given size by this criterion, one must rule out every candidate relation space of the corresponding dimension.

Over $\mathbf F_2$, each row relation can be viewed as a set of edges: the edges with coefficient one form its support. A nonzero feasible relation must contain an even number of edges because its weights sum to zero. Its support graph also cannot have a vertex of degree one. If $u$ is incident to just one support edge $uv$, that edge must be assigned in block $B_v$ to $u$, while no other row makes a nonzero contribution to that column, contradicting the required even column sum.

Any two of the six edges give a vertex of degree one. A set of four edges must use all four vertices, since three vertices can support at most three edges. The degrees sum to eight and each is at least two, so all four degrees are two and the edges form a four-cycle. Choosing six edges gives the full graph. Thus the only nonzero candidates are the three four-cycles and the full graph. The connectivity check and the condition on the sum in Section~\ref{s:20.13} show that all four candidates are individually realizable.

If a simultaneously realizable plane contained the full graph, any other nonzero vector would have to be a four-cycle, and their sum would consist of just two edges, a contradiction. Thus its three nonzero vectors would have to be the three four-cycles. Over the two-element field, \eqref{eq:20.14} gives exactly this plane, since each nonzero linear functional annihilates exactly one of the three weights. As shown above, this plane is not simultaneously realizable.

Thus the dimension can be reduced by at most one, and any four-cycle gives a one-dimensional reduction. By \eqref{eq:20.12},
\begin{equation}\label{eq:20.15}
\boxed{\mu_{\mathbf F_2}(\Delta_{4,2})=6-1=5.}
\end{equation}
The counting lower bound in \eqref{eq:19.7} gives only four here. Six points fit in a three-dimensional affine space with eight points, but they cannot satisfy all the required intersection conditions there. The proof above identifies exactly which conflicting assignments force the extra dimension.

Now take $D=\{0,1,2,3,4\}$ and $\Delta=\Delta_{5,3}$. Index the rows again by the omitted two-element sets, so the ten rows correspond to the ten edges of the complete graph. The minimal nonfaces are again $B_j=D\setminus\{j\}$. Over the two-element field, if row $uv$ has two allowed positions, the coefficients in them must be either $(1,0)$ or $(0,1)$. Thus choosing the entries in a block is equivalent to assigning each edge to an endpoint other than $j$.

Partition the vertices into $A=\{0,1\}$ and $A'=\{2,3,4\}$. If $j\in A$, assign each edge between the two groups to its endpoint in $A'$. If $j\in A'$, assign each such edge to its endpoint in $A$. Assign each edge within a group to either endpoint that has not been excluded. This rule satisfies \eqref{eq:20.1} in every row.

Consider just two four-cycles formed by edges between the groups:
\[
C_1=\{02,03,12,13\},\qquad
C_2=\{02,04,12,14\}.
\]
Fix any block. The edges of each cycle are all assigned to endpoints in the same group. Each of the two vertices of that cycle in the group receives two edges, and every other vertex receives none. Thus the four rows of the cycle sum to zero in every column indexed by a vertex. The two cycles are distinct and nonempty, so their edge indicator vectors are linearly independent over the two-element field. This single matrix therefore realizes both relations, giving $\mu_{\mathbf F_2}\le8$.

If the rank is at most seven, the row relation space must contain a three-dimensional subspace. The earlier argument ruling out the plane on four vertices does not apply directly, since each vertex now has four incident edges and the coefficients that cancel the vector weights need not be uniquely determined. We reduce the possibilities to a finite list and check each candidate block by block.

Over the two-element field, take ten coordinates corresponding, in order, to $01,02,03,04,\allowbreak 12,13,14,\allowbreak 23,24,34$. Using the first coordinate as the least significant bit, encode edge sets as integers from $0$ to $1023$. Vector addition is bitwise XOR. By the argument in Section~\ref{s:20.13}, the support of each nonzero row relation has an even number of edges and no vertex of degree one.

First retain the integers from $1$ to $1023$ that satisfy both conditions, and denote the resulting set by $\mathcal V$. This set is only a filter: its elements are not yet required to be individually realizable. All seven nonzero vectors of any simultaneously realizable three-dimensional space must lie in $\mathcal V$.

Start with $U=\{0\}$. At each step, try each $v\in\mathcal V$ in turn, requiring it to exceed the preceding basis vector if there is one, and form the coset $v+U$. Recurse only when both of the following conditions hold:
\begin{equation}\label{eq:20.16}
v+U\subseteq\mathcal V,\qquad v=\min(v+U).
\end{equation}
Replace $U$ by $U\cup(v+U)$. Since $0\notin\mathcal V$, we have $v\notin U$. Stop at dimension three.

For any candidate $H$ with $H\setminus\{0\}\subseteq\mathcal V$, choosing $v=\min(H\setminus U)$ satisfies \eqref{eq:20.16} at each step. Conversely, the final space of a branch with $U_0=0$ and $U_i=U_{i-1}+\mathbf F_2v_i$ satisfies
$$
U_3\setminus U_{i-1}=\bigsqcup_{j=i}^3(v_j+U_{j-1}).
$$
The coset minima $v_i<\cdots<v_3$ force $v_i=\min(U_3\setminus U_{i-1})$. Thus each space occurs once.

The computation gives $|\mathcal V|=151$ and a total of $245$ three-dimensional spaces satisfying the conditions.

Let $w_e\in\mathbf F_2^3$ be the three basis entries at edge $e$, as in \eqref{eq:20.13}. For block $B_j$, a state records the five endpoint sums in $(\mathbf F_2^3)^5$. Let $\iota_i$ insert a vector at endpoint $i$, with zeros elsewhere. Starting with $S_0=\{0\}$, for the $m$-th edge $e$ compute
$$
S_m=\bigcup_{i\in e\setminus\{j\}}\bigl(S_{m-1}+\iota_i(w_e)\bigr).
$$
Every assignment extends an earlier assignment by one allowed endpoint. Induction gives exactly the attainable sums, with duplicates removed. The block passes precisely when $0\in S_{10}$.

Counting how many of the five blocks pass for each candidate gives
\[
\begin{array}{c|rrrrrr}
\text{Number of blocks passed}&0&1&2&3&4&5\\ \hline
\text{Number of candidate spaces}&210&0&20&0&15&0
\end{array}
\]
Alternatively, the four edges at $j$ have forced endpoints and the other six give $2^6=64$ assignments. Test the five columns, including the zero column at $j$, against the three basis vectors. The accompanying script \texttt{verify\_IV.py} compares both tests on all $245\times5$ space--block pairs. It independently recovers the same spaces by enumerating reduced row echelon bases with every nonzero combination in $\mathcal V$.

No three-dimensional space passes all five block tests, so the rank is at least eight. Combining this lower bound with the upper bound from the two four-cycle relations in Section~\ref{s:20.13}, and using \eqref{eq:19.12} for the field of five elements, gives
\begin{equation}\label{eq:20.17}
\boxed{\mu_{\mathbf F_2}(\Delta_{5,3})=8,\qquad
\mu_{\mathbf F_5}(\Delta_{5,3})=4.}
\end{equation}
For the first equality, the lower bound uses the finite computation above, and an explicit construction gives the upper bound. The second equality follows directly from the construction with five distinct scalars and the lower bound from a four-element minimal nonface. The screening conditions themselves are not treated as sufficient here.

In the four-vertex example, the contradiction occurs within a single minimal nonface. Fix $H$ and a basis, and use the notation from Section~\ref{s:20.13} for $w_F$. Next fix $B$ and write $A_F=B\setminus F$. For each row, choose $s(F)\in A_F$, set the entry at $s(F)$ to one, and set all other entries to zero. Writing $e_i$ for the standard basis vector of $k^B$ indexed by $i$, the weighted column sums form the vector
\[
c_B=\sum_F e_{s(F)}\otimes w_F\in k^B\otimes k^d .
\]
The goal is to make this vector zero. In row $F$, if we subtract from the entry at $j$ a scalar $u$ and add it to the entry at $i$, where $i,j\in A_F$, then the row sum remains one and $c_B$ changes by
\[
u(e_i-e_j)\otimes w_F .
\]
Conversely, every change to the row that preserves its sum can be obtained this way. Fix $s(F)$ and apply the desired changes at the other positions one at a time; the row sum then determines the change at $s(F)$. Thus, let
\[
Z_B=\langle(e_i-e_j)\otimes w_F:F\in\mathcal F,\ i,j\in A_F\rangle .
\]
The class of $c_B$ in $(k^B\otimes k^d)/Z_B$ is independent of the initial choices. It is zero exactly when this block can satisfy all row relations simultaneously. If the class vanishes for every block, the assignments for the individual blocks can be assembled into a feasible family of matrices satisfying \eqref{eq:20.11}.

This quotient space still retains many directions that cannot be used. For example, the weighted sum at index $i$ can only be a linear combination of the weights $w_F$ for rows with $i\in A_F$. When making a change along $ij$, the available directions must come from weights for which $i,j\in A_F$.

\section{Simultaneous realization of relation spaces}\label{s:21.1}

Let $k$ be a field and let $\Delta$ be a simplicial complex on a finite totally ordered set $D$. Assume that $\Delta$ contains the empty face but is not the full simplex. Continue to use $\mathcal F,\mathcal B_\Delta,f$ for the family of facets, the family of minimal nonfaces, and the number of facets, respectively. Set
\[
E=k^{\mathcal F},\qquad
\langle h,p\rangle=\sum_{F\in\mathcal F}h_Fp_F,\qquad
E_{\Sigma=0}=\{h\in E:\langle h,\mathbf1\rangle=0\}.
\]
Elements of the same space $E$ serve two purposes. A column $p$ assigns a scalar to each facet, while a row relation $h$ specifies how to take a weighted sum of those scalars. We use the coordinate pairing and need not assume that its restriction to any given subspace is nondegenerate.

Fix $H\le E$. As in equation \eqref{eq:20.11}, if there is a feasible family of matrices such that $P_{\mathrm h}^{\mathsf T}H=0$, we say that $H$ can be simultaneously realized, or simply that $H$ is feasible. Set
\begin{equation}\label{eq:21.1}
W=H^*,\qquad w_F\in W,\qquad w_F(h)=h_F.
\end{equation}
Choose a basis of $H$, say $h^{(1)},\ldots,h^{(d)}$. The coordinates of $w_F$ in the dual basis are $(h_F^{(1)},\ldots,h_F^{(d)})^{\mathsf T}$, exactly the weights in equation \eqref{eq:20.13}. There is no need to fix this basis. If all $w_F$ annihilate $h\in H$, then every coordinate of $h$ is zero. A proper subspace of $H^*$ would have a nonzero common annihilator in $H$, so the $w_F$ span $W$.

If $H'\le H$, restriction of functionals gives a surjection $H^*\to(H')^*$ that sends each $w_F$ to evaluation at the same row on $H'$. When we test the obstruction on a subspace, all weights must be projected along this same map.

Fix $B\in\mathcal B_\Delta$. Consider only the column of each matrix $P_i$ indexed by $B$, and call this collection of columns the $B$ block. Set $A_F=B\setminus F$, which is always nonempty. For now, write $p_i(F)=P_i(F,B)$. Equations \eqref{eq:20.1} and \eqref{eq:20.13} become
\begin{equation}\label{eq:21.2}
\begin{aligned}
&p_i(F)=0\quad(i\notin A_F),\qquad \sum_{i\in A_F}p_i(F)=1,\\
&\sum_F p_i(F)w_F=0\qquad(i\in B).
\end{aligned}
\end{equation}
The first line imposes a condition for each $F$, and the second imposes one for each $i$. Start by satisfying only the first line. The weighted sum at position $i$ must then lie in the span of the weights of all rows that allow $i$. When moving from $i$ to $j$, only rows that allow both positions can be used.

For nonempty $S\subseteq B$, define
\begin{equation}\label{eq:21.3}
W_S(H)=\langle w_F:S\subseteq A_F\rangle\le W.
\end{equation}
Take the span to be zero when there are no generators. Once $H$ is fixed, abbreviate this space to $W_S$, and write $W_i,W_{ij}$ for the singleton and two-element cases, respectively. If $R\subseteq S$ and $R$ is nonempty, then $W_S\subseteq W_R$, since fewer rows allow all of a larger set of positions.

In particular, $W_{ij}\subseteq W_i\cap W_j$, and equality need not hold. For example, take two isolated vertices on $D=\{1,2\}$ and set $H=k(1,-1)$. The only $B$ is $12$, and each of the two rows allows just one position. Both vertex spaces are the one-dimensional space $W$, but no row allows both vertices, so $W_{12}=0$. The forced assignment gives a nonzero zero-chain whose two components sum to zero. Using the intersection in place of the edge space would make that chain a boundary and wrongly declare the relation realizable.

Use the standard simplicial boundary $\partial_{\rm s}$. The coefficients vary with the face, so write the chain groups as
\[
C_r(B;H)=\bigoplus_{\substack{S\subseteq B\\ |S|=r+1}}W_S(H)
\quad (r\ge0).
\]
For $S=\{i_0,\ldots,i_r\}$ with $i_0<\cdots<i_r$, write $[i_0,\ldots,i_r]v$ for the chain with coefficient $v\in W_S$ at $S$ and zero elsewhere. For $r\ge1$, define
\[
\partial_{\rm s}([i_0,\ldots,i_r]v)
=\sum_{a=0}^r(-1)^a[i_0,\ldots,\widehat i_a,\ldots,i_r]v .
\]
The hat indicates deletion of that index. The inclusions in equation \eqref{eq:21.3} ensure that every term is well defined. Deleting two vertices in either order gives the same vector with opposite signs, so $\partial_{\rm s}^2=0$. Augment in degree zero with the sum map $\varepsilon$ to obtain
\begin{equation}\label{eq:21.4}
\bigoplus_{i<j}W_{ij}\xrightarrow{\partial_{\rm s}}
\bigoplus_i W_i\xrightarrow{\varepsilon}W,\qquad
\partial_{\rm s}([i,j]v)=[j]v-[i]v .
\end{equation}
We identify $[i]v$ with the element from Section~\ref{s:20.13} written as $e_i\otimes v$. For $i<j$ with $i,j\in A_F$, moving the scalar $u$ from $i$ to $j$ in row $F$ changes the chain by exactly $\partial_{\rm s}([i,j]u w_F)$. Moving in the opposite direction corresponds to the negative chain. Every boundary sums to zero.

We will use both versions of degree-zero homology. With only nonnegative degrees, $H_0(C_\bullet)=C_0/\operatorname{im}\partial_{\rm s}$. After adjoining the sum map, write $\widetilde H_0(C_\bullet)=\ker\varepsilon/\operatorname{im}\partial_{\rm s}$. The latter embeds naturally in the former. Here $\operatorname{im}\partial_{\rm s}$ denotes the image of the boundary from degree one to degree zero.

Choose $s(F)\in A_F$ for each row and initially assign that row's unit to $s(F)$. This gives the zero-chain
\begin{equation}\label{eq:21.5}
c_B=\sum_F[s(F)]w_F,\qquad \varepsilon(c_B)=\sum_F w_F .
\end{equation}
If we change the choices to $s'(F)$, then in each row the difference between the two zero-chains is either the boundary of a chain on an oriented edge or zero. Thus the class of $c_B$ in $H_0$ is independent of the choices.

For all sums in the second line of equation \eqref{eq:21.2} to vanish, it is necessary that $\sum_F w_F=0$. Evaluating this vector at $h\in H$ gives $\sum_F h_F$. Thus the necessary condition is exactly $H\le E_{\Sigma=0}$. We check this condition first from now on. If it holds, define
\begin{equation}\label{eq:21.6}
\omega_B(H)=[c_B]\in\widetilde H_0(C_\bullet(B;H)).
\end{equation}
This is the obstruction to simultaneous realization used in this section. It is a specific element of the homology group, and the criterion requires only that this element vanish. Even if the group itself is nonzero, we may still have $[c_B]=0$.

Compare this class with the class in the quotient by $Z_B$ at the end of Section~\ref{s:20.1}, in Subsection~\ref{s:20.13}. The space of zero-chains embeds in $k^B\otimes W$. By equation \eqref{eq:21.4}, the image of the boundary is spanned by $(e_j-e_i)\otimes w_F$ with $i,j\in A_F$, and, under the dual-basis identification of $W$ with $k^d$, is exactly the subspace from Section~\ref{s:20.13} denoted by $Z_B$. Thus the natural map from $\widetilde H_0$ to $(k^B\otimes W)/Z_B$ is injective, and it sends the class in equation \eqref{eq:21.6} to the earlier class.

If $H'\le H$, restriction of functionals $H^*\to(H')^*$ sends each row evaluation $w_F$ in \eqref{eq:21.1} to the corresponding evaluation on $H'$. It therefore gives, for each $S$, a surjection from $W_S(H)$ onto $W_S(H')$ and commutes with both the boundary and the sum map. If $H\le E_{\Sigma=0}$, then $H'\le E_{\Sigma=0}$ as well. The same choices $s(F)$ give representatives on both sides, so $\omega_B(H)$ maps to $\omega_B(H')$.

\begin{theorem}\label{res1-21.1}
$H$ can be simultaneously realized if and only if $H\le E_{\Sigma=0}$ and, for every $B\in\mathcal B_\Delta$, we have $\omega_B(H)=0$.
\end{theorem}

\begin{proof}
Fix $B$ and let $p$ satisfy the first line of \eqref{eq:21.2}. For $c(p)=\sum_F\sum_{i\in A_F}[i]p_i(F)w_F$, the row sums give
\[
c(p)-c_B=\sum_F\sum_{i\in A_F\setminus\{s(F)\}}
p_i(F)\bigl([i]-[s(F)]\bigr)w_F .
\]
Each term is a boundary since $w_F\in W_{i,s(F)}$. If $c(p)=0$, then $c_B$ is a boundary and $\sum_F w_F=\varepsilon(c_B)=0$. In particular $H\le E_{\Sigma=0}$.

Conversely, if $\omega_B(H)=0$, choose $z\in C_1(B;H)$ with $\partial_{\rm s}z=-c_B$. For $i<j$ write
$$
z_{ij}=\sum_{F:\,i,j\in A_F}u_{ij,F}w_F .
$$
Take $u_{ij,F}=0$ on the other rows. For $i\in B$ put
$$
p_i(F)=\mathbf1_{\{s(F)\}}(i)
+\sum_{\substack{j\in B\\j<i}}u_{ji,F}
-\sum_{\substack{j\in B\\j>i}}u_{ij,F}.
$$
Each coefficient occurs at two allowed positions with opposite signs, so every row still sums to one. The new chain is $c(p)=c_B+\partial_{\rm s}z=0$. Choosing these columns for each $B$ gives \eqref{eq:20.11}.
\end{proof}

Once $H$ is given, it suffices to solve a collection of systems of linear equations. If we also seek a feasible subspace of dimension $d$, we must choose among all $d$-dimensional subspaces to find $H$. The linear criterion for a fixed subspace does not reduce that choice to a single linear elimination.

\subsection{Dual criterion and minimum detection dimension}\label{s:21.6}

If the linear equations have no solution, there is a functional that vanishes on every allowed change but not on the vector to be eliminated. For equation \eqref{eq:21.4}, choose $\phi_i\in W^*$ at each position and define a functional on zero-chains by
\[
\Phi\bigl(\sum_i[i]v_i\bigr)=\sum_i\phi_i(v_i).
\]
Every functional on zero-chains can be written this way: restrict it to each direct summand $W_i$ and then extend each restriction to $W$. The extensions are not unique, but their values on the vectors in question do not change.

\begin{proposition}\label{res0-21.2}
Fix $B\in\mathcal B_\Delta$ and suppose $H\le E_{\Sigma=0}$. Then $\omega_B(H)\ne0$ if and only if there is a family $\phi_i\in W^*$ such that
\begin{equation}\label{eq:21.7}
\begin{aligned}
(\phi_i-\phi_j)(w_F)&=0 &&(F\in\mathcal F,\ i,j\in A_F),\\
\sum_F\phi_{s(F)}(w_F)&\ne0 .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
For $i<j$ in $B$ and $w\in W_{ij}$,
$$
\Phi(\partial_{\rm s}([i,j]w))=(\phi_j-\phi_i)(w).
$$
The shared $w_F$ span $W_{ij}$. Thus \eqref{eq:21.7} says that $\Phi$ vanishes on $\operatorname{im}\partial_{\rm s}$ but $\Phi(c_B)\ne0$, so $c_B$ is not a boundary.

Conversely, if $c_B\notin\operatorname{im}\partial_{\rm s}$, extend the functional $b+\lambda c_B\mapsto\lambda$ on $\operatorname{im}\partial_{\rm s}\oplus kc_B$ to $C_0$ by completing a basis. Its components satisfy \eqref{eq:21.7}.
\end{proof}

The first line also shows that the sum in the second line is independent of $s(F)$. For a given row, the functionals at the allowed positions need only agree on that one $w_F$. Requiring $\phi_i=\phi_j$ as an equality of functionals on all of $W$ would rule out the witness below.

\begin{example}[Dual obstruction]

Use equation \eqref{eq:20.14} again. In $\Delta_{4,2}$, the rows are indexed by the omitted edges, $a,b$ form a basis of $W=k^2$, and we set $c=-a-b$. The six row weights are
\[
w_{12}=w_{34}=a,\quad w_{13}=w_{24}=b,\quad w_{14}=w_{23}=c .
\]
Take $B=B_4=\{1,2,3\}$. An edge containing $4$ can only be assigned to its other endpoint. Initially assign each remaining edge to its smaller endpoint. The three positions then receive $c+a+b,b+c,a$, respectively, so
\[
c_B=(0,-a,a)\in W\oplus W\oplus W.
\]
All three vertex spaces are $W$, and the edge spaces are $W_{12}=ka$, $W_{13}=kb$, and $W_{23}=kc$. Write $a^*,b^*$ for the dual basis and take
\[
\phi_1=0,\qquad\phi_2=b^*,\qquad\phi_3=a^* .
\]
On edge $12$, both endpoint functionals vanish on $a$. On edge $13$, both likewise vanish on $b$. On edge $23$, their common value on $c$ is $-1$. A row with only one allowed position imposes no equality condition. But $\Phi(c_B)=b^*(-a)+a^*(a)=1$. This gives a nonzero obstruction in any characteristic.

We can also compute the space containing the obstruction. The summation map is surjective from a six-dimensional space onto a two-dimensional space, so its kernel has dimension four. The boundaries of the three edges are linearly independent: at the first position, the independence of $a,b$ forces the coefficients of the first two edges to vanish, and the second position then forces the third coefficient to vanish as well. Thus $\widetilde H_0$ is exactly one-dimensional, and $[c_B]$ is a generator.

Section~\ref{s:20.13} shows that every line in this relation space is feasible. To describe the witnesses on $B_4$, note that after subtracting $\phi_1$, the conditions on edges $12$ and $13$ force $\phi_2-\phi_1$ and $\phi_3-\phi_1$ to be multiples of $b^*$ and $a^*$, respectively; the condition on edge $23$ makes the two multiples equal, and a nonzero witness requires their common scalar to be nonzero.

\end{example}

Suppose $H\le E_{\Sigma=0}$ is infeasible. Define
\[
\delta_\Delta(H)=\min\{\dim H': H'\le H,\ H'\text{ is infeasible}\}.
\]
The zero space is feasible. For an infeasible $H\le E_{\Sigma=0}$ choose $B$ and $(\phi_i)$ as in Theorem~\ref{res1-21.1} and Proposition~\ref{res0-21.2}. Let $i_0\in B$ and $\psi_i=\phi_i-\phi_{i_0}$. The differences are unchanged, and
$$
\sum_F\psi_{s(F)}(w_F)
=\sum_F\phi_{s(F)}(w_F)-\phi_{i_0}\Bigl(\sum_F w_F\Bigr)
=\sum_F\phi_{s(F)}(w_F).
$$
Write $\psi_i(\lambda)=\lambda(h_i)$ for the unique $h_i\in H$ given by finite-dimensional duality. Let $H'=\langle h_i:i\in B\rangle$. Since $h_{i_0}=0$, $\dim H'\le |B|-1$. On $(H')^*$ the functionals $\lambda\mapsto\lambda(h_i)$ have values $(w_F|_{H'})(h_i)=\psi_i(w_F)$, so \eqref{eq:21.7} still holds. Hence $H'$ is infeasible.

\begin{theorem}\label{res1-21.3}
For the infeasible subspace $H\le E_{\Sigma=0}$, take the minimum over all blocks $B$ and families of functionals satisfying equation \eqref{eq:21.7}, with a basepoint $i_0\in B$ chosen for each block. Then
\begin{equation}\label{eq:21.8}
\delta_\Delta(H)=
\min_{B,(\phi_i)}\dim\langle\phi_i-\phi_{i_0}:i\in B\rangle .
\end{equation}
\end{theorem}

\begin{proof}
The preceding construction gives $\delta_\Delta(H)\le\dim\langle\phi_i-\phi_{i_0}:i\in B\rangle$ for every witness. Conversely, choose an infeasible $H'\le H$ of dimension $\delta_\Delta(H)$. By Theorem~\ref{res1-21.1} and Proposition~\ref{res0-21.2}, some block $B$ has a witness $(\phi'_i)$ for $H'$.

Let $\pi\colon H^*\to(H')^*$ be restriction and $\phi_i=\phi'_i\circ\pi$. Since $\phi_i(w_F)=\phi'_i(w_F|_{H'})$, these functionals satisfy \eqref{eq:21.7} for $H$. Their differences lie in $\operatorname{im}\pi^*$, so
$$
\dim\langle\phi_i-\phi_{i_0}:i\in B\rangle
\le\dim\operatorname{im}\pi^*=\dim H'=\delta_\Delta(H).
$$
Here $\pi^*$ is injective since every functional on $H'$ extends to $H$.
\end{proof}

Changing the basepoint $i_0$ does not change the span, since the difference between any two terms is the difference of their respective differences from the same basepoint. If $H$ does not satisfy the zero-sum condition to begin with, choose any $h\in H$ whose coordinates have nonzero sum. The line $kh$ is already infeasible.

Let $b=\max_{B\in\mathcal B_\Delta}|B|$. Under the zero-sum condition, equation \eqref{eq:21.8} shows that if $H$ is infeasible, it already contains an infeasible subspace of dimension at most $b-1$. If $b=1$, each block has just one allowed index, and the zero-sum condition alone suffices.

\begin{definition}\label{res4-21.4}
If every singleton in $D$ is a face and every set of vertices in which each pair forms an edge is a face, then $\Delta$ is called a flag complex. Equivalently, every minimal nonface has two elements. Any larger minimal nonface would have all its two-element subsets as faces. Conversely, if every minimal nonface has two elements, every singleton is a face, and any nonface whose pairs are all edges would contain a two-element minimal nonface, a contradiction.
\end{definition}

\begin{corollary}\label{res2-21.5}
For a flag complex, $H$ is feasible if and only if every line in it is feasible.
\end{corollary}

\begin{proof}
Any matrix family annihilating $H$ annihilates each line in $H$. Conversely, if every line is feasible, then $H\le E_{\Sigma=0}$. If $H$ were infeasible, the bound above would give $1\le\delta_\Delta(H)\le 2-1$, contradicting the line tests.
\end{proof}

All lines must be tested. The lines spanned by individual basis vectors need not suffice.

We can also examine a two-element block $B=\{i,j\}$ directly. Sum the weights of the rows for which only $i$ is allowed to obtain $u$. The weights of the rows that allow both positions span $W_{ij}$. Initially assign all rows of the latter kind to $j$. When the total sum is zero, the zero-chain is $(u,-u)$, so this block is feasible precisely when
\begin{equation}\label{eq:21.9}
u=\sum_{F:A_F=\{i\}}w_F\ \in W_{ij}.
\end{equation}
If $u$ does not belong to this space, choose a functional that vanishes on $W_{ij}$ but not on $u$. Under $W^*\cong H$, this functional corresponds to a nonzero $h\in H$. Restricting the row weights to $(kh)^*$ makes the edge space zero but leaves the image of $u$ nonzero, so \eqref{eq:21.9} detects failure on the line $kh$.

Work over the rationals with three isolated vertices, and list the facets in the order of the three singletons. Set
\[
h=(1,1,-2),\qquad g=(1,-2,1),\qquad H=\langle h,g\rangle .
\]
Both vectors have coordinate sum zero, and every coordinate is nonzero. By the three-vertex path calculation in Section~\ref{s:20.8}, the line spanned by each vector is feasible. But $h-g=(0,3,-3)$. Take $B=\{2,3\}$. The first facet allows both positions, and each of the last two rows allows only one. After restricting the weights to $k(h-g)$ and evaluating at $h-g$, the row allowing both positions has weight zero, while the row allowing only position $2$ has weight $-3$, so equation \eqref{eq:21.9} fails.

In the dual basis corresponding to $h,g$, the weights are $w_1=(1,1)^{\mathsf T}$, $w_2=(1,-2)^{\mathsf T}$, and $w_3=(-2,1)^{\mathsf T}$. The edge space is $kw_1$, and $u=w_3$ does not belong to this line. The functional taking the difference of the two coordinates gives precisely the direction missed above.

We can also read Theorem~\ref{res1-20.2} in reverse. When $H=kh$, discard the zero-weight rows and join each remaining row to its allowed positions to obtain a bipartite graph. On the row side, join two row vertices whenever they share a position; projecting onto this side gives $\Gamma_B(\mathcal S)$. On the position side, join two positions whenever they share a nonzero-weight row; projecting onto this side gives the nonzero edges in equation \eqref{eq:21.4}. After deleting positions incident to no nonzero-weight row in the bipartite graph, the connected components on the two sides correspond bijectively.

In each component, the coordinate sum of $c_B$ is the sum of the row weights in that component. In dimension one each nonzero edge space is all of $W$, so edge differences span the zero-sum chains in each connected component. Thus equation \eqref{eq:21.6} recovers equation \eqref{eq:20.9} exactly. In higher dimensions, only vectors in $W_{ij}$ can be moved along an edge, so connectivity alone no longer suffices.

\subsection{Minimal infeasible subspaces of arbitrary dimension}\label{s:21.11}

The plane for $\Delta_{4,2}$ in Section~\ref{s:21.6} has $\delta_\Delta(H)=2$. We now construct examples of every detection dimension $d\ge2$.

\begin{theorem}\label{res1-21.6}
Given any field $k$ and any integer $d\ge2$, there exist a finite simplicial complex $\Delta$ and a $d$-dimensional relation space $H\le E_{\Sigma=0}$ such that $H$ is infeasible but every proper subspace is feasible.
\end{theorem}

\begin{proof}
Let $W=k^d$ with basis $e_1,\ldots,e_d$ and dual basis $\epsilon_1,\ldots,\epsilon_d$. Write
\[
p_0=0,\qquad p_i=\epsilon_i\quad(1\le i\le d).
\]
By \eqref{eq:21.8}, it suffices to construct one block with a witness and to force the differences in every witness to span $W^*$. We use a vertex $z$ to distinguish this block from all the others.

Choose a prime $\ell>2d+1$, for instance a prime divisor of $(2d+1)!+1$. Let
$$
D=\{z\}\sqcup\bigsqcup_{i=0}^d G_i,\qquad
G_i=\{(i,a):a\in\mathbb Z/\ell\mathbb Z\}.
$$
Take $m=|D|$ and $\Delta=\Delta_{m,m-2}$. As in Section~\ref{s:20.13}, the facets are indexed by omitted edges $uv$ and the minimal nonfaces are $B_j=D\setminus\{j\}$. Write $w_{uv}\in W$ for the weight of row $uv$. In $B_j$, a row with $u,v\ne j$ requires
\begin{equation}\label{eq:21.10}
\phi_u(w_{uv})=\phi_v(w_{uv})
\end{equation}
by \eqref{eq:21.7}. A row incident to $j$ contributes only at its other endpoint. All unspecified weights are zero.

\emph{Edges within a group.}
For each $i$ and $1\le s\le d$, assign
$$
w_{(i,a),(i,a+s)}=e_s\qquad(a\in\mathbb Z/\ell\mathbb Z).
$$
Distinct steps cannot agree up to sign modulo $\ell$. Since $\ell$ is prime, each step gives a cycle through the entire group. Removing at most one vertex leaves it connected. By \eqref{eq:21.10} the functionals at the remaining vertices agree on every $e_s$. Denote their common value in $W^*$ by $q_i$.

\emph{Edges between groups.}
For $i<j$, give $d-1$ distinct edges between $G_i$ and $G_j$ the following weights, one per edge:
$$
\begin{cases}
\{e_s:1\le s\le d,\ s\ne j\},&i=0,\\
\{e_s:1\le s\le d,\ s\notin\{i,j\}\}\cup\{e_i+e_j\},&i>0.
\end{cases}
$$
These vectors are independent and form a basis of $\ker(p_i-p_j)$. In $B_z$ both endpoints of every such edge remain, so
\[
q_i-q_j\in (\ker(p_i-p_j))^\perp=k(p_i-p_j).
\]
In particular $q_i=q_0+c_i\epsilon_i$ for $i>0$. For $1\le i<j\le d$,
\[
c_i\epsilon_i-c_j\epsilon_j=c_{ij}(\epsilon_i-\epsilon_j).
\]
Comparison on $e_i,e_j$ gives $c_i=c_{ij}=c_j$ even in characteristic two. Conversely, all the edge equalities in $B_z$ hold for
\begin{equation}\label{eq:21.11}
q_i=q_0+c p_i\qquad(0\le i\le d).
\end{equation}

\emph{Edges at $z$.}
In each group use two distinct edges for each $s$:
$$
w_{z,(i,2s-2)}=e_s,\qquad w_{z,(i,2s-1)}=-e_s\qquad(1\le s\le d).
$$
In $B_j$ with $j\ne z$, at least one edge of each pair retains both endpoints. The cycle argument in Section~\ref{s:21.11} and \eqref{eq:21.10} give $q_i(e_s)=\phi_z(e_s)$ for all $i,s$. Only constant assignments remain possible. In $B_z$ the two contributions cancel, also in characteristic two.

\emph{The value in $B_z$.}
Take $q_i=p_i$ in \eqref{eq:21.11}. In $G_i$ with $i>0$, only the $\ell$ edges of step $i$ contribute. Between $G_i$ and $G_j$ with $0<i<j$, only the edge of weight $e_i+e_j$ contributes. Each contribution is one, and $p_0=0$. Thus the current value in \eqref{eq:21.7} is
$$
\beta=\sum_{i=1}^d\ell+\sum_{1\le i<j\le d}1=d\ell+\binom d2\quad\text{in }k.
$$
The edge from $z$ to $(1,2d)$ is unused. Give it weight $(1-\beta)e_1$. Its only allowed endpoint in $B_z$ belongs to $G_1$, so the value becomes $\beta+(1-\beta)p_1(e_1)=1$.

Let $v$ be the sum of the weights so far. Give the edge from $(0,0)$ to $(0,d+1)$ weight $-v$. Both cyclic steps $d+1$ and $\ell-d-1$ exceed $d$, so the edge is unused. This makes $\sum_F w_F=0$ without changing the value for $q_i=p_i$. Both corrections preserve all the solutions just described.

The weights include the basis of $W$. Hence
$$
\iota\colon W^*\longrightarrow E,\qquad
\lambda\longmapsto(\lambda(w_F))_{F\in\mathcal F}
$$
is injective. Its image $H$ has dimension $d$ and lies in $E_{\Sigma=0}$. The dual of $\iota\colon W^*\to H$ carries evaluation at $F$ to $w_F$ via $W^{**}\simeq W$, since $(\iota\lambda)_F=\lambda(w_F)$.

Every constant assignment has value zero. In $B_z$ the value for \eqref{eq:21.11} is $q_0(\sum_F w_F)+c=c$. Taking $c=1$ proves infeasibility by Proposition~\ref{res0-21.2} and Theorem~\ref{res1-21.1}. Every witness has $c\ne0$, so
$$
\langle q_i-q_0:1\le i\le d\rangle
=\langle c\epsilon_i:1\le i\le d\rangle=W^* .
$$
By \eqref{eq:21.8}, $\delta_\Delta(H)=d$. Hence every proper subspace of $H$ is feasible.
\end{proof}

\begin{example}[The field of three elements]

Let $d=2,\ell=7,k=\mathbf F_3$. Each of the three groups has seven vertices, giving twenty-two vertices in all with $z$. There are $\binom{22}{2}=231$ facets, and the rows are indexed by the omitted edges. Within each group, assign weight $e_1$ to the edges of the step-one 7-cycle and weight $e_2$ to the edges of the step-two 7-cycle.

Use one edge between the groups for each of the three pairs $01,02,12$, with respective weights $e_2,e_1,e_1+e_2$. Assign the edges from $z$ to the vertices numbered $0,1,2,3$ in each group the respective weights $e_1,-e_1,e_2,-e_2$. For the calibration choice $q_0=0,c=1$ on $B_z$, the value before reduction in the field is $2\cdot7+1=15$, which is zero in the field of three elements, so assign the edge from $z$ to the vertex numbered $4$ in group one the weight $e_1$.

Check the sum of the weights. The weights within groups sum to $21(e_1+e_2)$, those between groups sum to $2(e_1+e_2)$, and the paired edges to $z$ cancel. After adding the weight $e_1$ above, the sum is $24e_1+23e_2=2e_2$. Finally, assign the edge $03$ in group zero the weight $e_2$ to make the sum zero.

On $B_z$, the two coordinates of $q_0$ and the value of $c$ freely determine the solutions to the equality conditions, so the solution space has dimension three. The value is $c$. On each of the other twenty-one blocks, the solution space has dimension two and the value is identically zero. Thus every one-dimensional subspace of $H$ is feasible, but the full two-dimensional space is not. The same phenomenon already occurs with just four vertices in Section~\ref{s:21.6}. The extra vertices here allow the construction to be extended to arbitrary $d$ by exactly the same steps.

Theorem~\ref{res1-21.6} gives $\delta_\Delta(H)=d$ for the constructed $H$. Other $d$-dimensional subspaces for the same $\Delta$ may be feasible. Although the bound $|B|-1$ in \eqref{eq:21.8} need not be sharp, no bound independent of $\Delta$ can hold.

\end{example}

Fixing the old solution and fixing only the relation space give different extension problems.

First consider three isolated vertices over the field of rational numbers, with the three singleton facets ordered as before. Let $H=0$ and $g=(1,1,-2)$. Fix $B=\{1,2\}$. Assign the entire first row to the second position and the entire second row to the first position. If, in the third row, we assign $x$ to the first position and the remainder $1-x$ to the second, then
\[
p_1=(0,1,x)^{\mathsf T},\qquad
p_2=(1,0,1-x)^{\mathsf T}.
\]
Every $x$ satisfies the old requirements. With $x=0$, the two pairings with $g$ are $1,-1$. With $x=1/2$ instead, both pairings are zero. Assignments can also be chosen on the other two blocks, since Section~\ref{s:21.6} established that $kg$ is feasible. A single failure rules out only that particular choice of the old solution.

\section{Relative extension of relations}\label{s:22.1}

As in Section~\ref{s:21.1}, use $E=k^{\mathcal F}$ and the coordinate pairing. Suppose $H\le E_{\Sigma=0}$ is already feasible. Write $H^\perp$ for the set of all vectors in $E$ that pair to zero with every element of $H$. In Section~\ref{s:20.8}, $\mathcal U_i$ denotes the set of facets not containing $i$. In $E$, define
\[
U_i=\{p:p(F)=0\text{ if }i\in F\},\qquad M_i(H)=U_i\cap H^\perp .
\]
$U_i$ is the space of functions supported on $\mathcal U_i$. For a given $B\in\mathcal B_\Delta$, the columns with $i\notin B$ are identically zero, so we list only those with $i\in B$. Equation \eqref{eq:21.2} reads
\begin{equation}\label{eq:22.1}
p_i\in M_i(H),\qquad \sum_{i\in B}p_i=\mathbf1 .
\end{equation}
Thus $H$ is feasible if and only if, for every $B$, we have $\mathbf1\in\sum_{i\in B}M_i(H)$. This reduces the problem for a family of matrices to several independent summation problems.

Fix $B$ and keep the functions at the different positions separate in a direct sum. Let
\[
R_B(H)=\ker\left(\bigoplus_{i\in B}M_i(H)
\xrightarrow{\ \sum\ } E\right).
\]
Choose an old solution $p=(p_i)$. The difference of any two old solutions has each column in the corresponding $M_i(H)$, and the columns sum to zero. Conversely, adding any element of $R_B(H)$ to $p$ leaves each column in its original space and preserves the sum $\mathbf1$. Hence the set of old solutions is exactly $p+R_B(H)$.

Here $R_B(H)$ records the actual changes row by row and column by column. In Section~\ref{s:20.13}, $Z_B$ is the space of changes in the tuple of weighted sums at the individual positions. A nonzero change can be entirely invisible in the old weighted sums. This is precisely the freedom we use in this section.

Let $H^+$ contain $H$. If $H^+$ is not contained in $E_{\Sigma=0}$, then it is infeasible by Theorem~\ref{res1-21.1} in Section~\ref{s:21.1}. Otherwise, set $Q=H^+/H$. It remains to determine which new pairings have not yet been made zero.

Take $v_i\in M_i(H)$. For $[g]\in Q$, define
\[
r_i(v_i)([g])=\langle g,v_i\rangle .
\]
Changing the representative amounts to adding an element to $g$ from $H$. Since $v_i\in H^\perp$, the value does not change, so $r_i(v_i)$ is an element of $Q^*$. It is zero if and only if $v_i$ also annihilates all of $H^+$. Combining the maps at all positions gives
\[
r_B:\bigoplus_{i\in B}M_i(H)\longrightarrow
\bigoplus_{i\in B} Q^*,\qquad (v_i)\longmapsto(r_i(v_i)).
\]
For an old solution $p$, summing the component values gives $\langle g,\mathbf1\rangle=0$. For $z\in R_B(H)$, the same summation gives $\langle g,0\rangle=0$. Write $\varepsilon_Q$ for the map that sums the components on the right into $Q^*$. Thus $r_B(p)$ and every $r_B(z)$ with $z\in R_B(H)$ lie in $\ker\varepsilon_Q$.

\begin{definition}\label{res4-22.1}
Using the old solution $p$, define the relative obstruction to the extension
\begin{equation}\label{eq:22.2}
o_B(H,H^+)=[r_B(p)]\in
\frac{\ker\varepsilon_Q}{r_B(R_B(H))}.
\end{equation}
\end{definition}

Replacing $p$ by $p+z$ changes the representative only by an element of the denominator, so the class is independent of the choice of old solution. If $H^+=H$, then $Q=0$ and the obstruction is automatically zero. If $H=0$, every change supported at allowed positions that preserves the row sums is available, and we recover the problem of modifying solutions from Section~\ref{s:20.13}.

\begin{theorem}\label{res1-22.2}
Suppose $H\subseteq H^+\subseteq E_{\Sigma=0}$ and $H$ is feasible. Then $H^+$ is feasible if and only if every minimal nonface $B$ satisfies $o_B(H,H^+)=0$.
\end{theorem}

\begin{proof}
A new solution must first be an old solution, so in block $B$ it has the form $p+z$, where $z\in R_B(H)$. It satisfies all the new conditions if and only if
\begin{equation}\label{eq:22.3}
r_B(z)=-r_B(p).
\end{equation}
This equation is solvable exactly when the class in \eqref{eq:22.2} is zero. Choosing one solution for each $B$ gives the entire matrix family.
\end{proof}

In particular, if $H^+=H+kg$ and $g\notin H$, then $\{[g]\}$ is a basis of $Q$. Evaluation on this basis identifies $Q^*$ with $k$. Choose a basis of $R_B(H)$, say $z^1,\ldots,z^s$, where $z^j=(z_i^j)_{i\in B}$. Write
\[
A_B(g)_{ij}=\langle g,z_i^j\rangle,\qquad
b_B(g)_i=\langle g,p_i\rangle .
\]
Writing $z=\sum_j x_j z^j$, equation \eqref{eq:22.3} becomes $A_B(g)x=-b_B(g)$. The condition for this block to pass is therefore
\begin{equation}\label{eq:22.4}
\operatorname{rank}A_B(g)=
\operatorname{rank}[\,A_B(g)\mid b_B(g)\,].
\end{equation}
If $R_B(H)=0$, the left-hand side is the rank of a matrix with no columns, hence zero, so the condition is simply $b_B(g)=0$. If we use $cg+h$ instead, where $c\ne0,h\in H$, the pairing values on both sides are simply multiplied by $c$, leaving the test unchanged. Thus a candidate direction for a one-step extension is the line $k(g+H)$ in $E_{\Sigma=0}/H$, viewed as a point of the projective space $\mathbf P(E_{\Sigma=0}/H)$ of such lines. For each $B$, equation \eqref{eq:22.4} tests a given point of this space in block $B$.

\begin{example}[Isolated vertex]

Use the solution from Section~\ref{s:21.11} with $x=0$ as the old solution. On $B=12$, we have $p_1=(0,1,0)^{\mathsf T}$ and $p_2=(1,0,1)^{\mathsf T}$. Take $H=0$ and $g=(1,1,-2)$ over the field of rational numbers. Each of the first two rows has only one allowed position, so only the third row can be changed while preserving the row sums. Thus a basis of $R_B(0)$ consists of the single vector $z=(e_3,-e_3)$.

Computing the entries gives
\[
A_B(g)=\begin{pmatrix}-2\\2\end{pmatrix},\qquad
b_B(g)=\begin{pmatrix}1\\-1\end{pmatrix}.
\]
Appending the right-hand-side column does not change the rank, and the solution is $x=1/2$. The corrected third row has one half in each of its two positions. Now use $kg$ as the old space. Any further change must satisfy $-2x=0$, so $R_B(kg)=0$.

Next try adding $u=(1,-2,1)$. Pairing it with the two corrected columns gives
\[
\langle u,p_1+\tfrac12 e_3\rangle=-\tfrac32,\qquad
\langle u,p_2-\tfrac12 e_3\rangle=\tfrac32 .
\]
No adjustments of the old solution are available, so the relative obstruction is nonzero. Yet the line $ku$ is feasible on its own. Section~\ref{s:21.6} found an infeasible line using the difference $g-u$. Here, starting from a realization of $kg$, we show that adjoining $u$ gives an infeasible extension.

In this example, adding the first relation leaves no freedom in this block. In general, the new pairing values of an adjustment in $R_B(H)$ give a boundary in the new complex that lies in the kernel complex in degree zero. If it is not already a boundary in the kernel complex, its class there comes from first homology of the old complex. To distinguish the two, we first consider the old and new chain complexes together.

\end{example}

\subsection{The connecting homomorphism and correction of solutions}\label{s:22.5}

Keep $B$ fixed. Abbreviate the notation for the nonaugmented chain complexes introduced above as follows:
\[
C^+_\bullet=C_\bullet(B;H^+),\qquad C_\bullet=C_\bullet(B;H).
\]
The superscript $+$ simply marks the larger relation space. Write $w_F^+,w_F$ for the coordinate evaluations in the new and old systems, respectively. The restriction map $(H^+)^*\to H^*$ is surjective, and its kernel is naturally identified with $Q^*$. For each nonempty $S\subseteq B$, each $w_F^+$ restricts to the corresponding $w_F$, giving a surjection:
\[
W_S(H^+)\longrightarrow W_S(H),\qquad
K_S=\ker\bigl(W_S(H^+)\to W_S(H)\bigr)
=W_S(H^+)\cap Q^* .
\]
The maps between faces are inclusions, so the same boundary maps make the $K_S$ into a chain complex $K_\bullet$. Taking direct sums in each degree gives a short exact sequence:
\begin{equation}\label{eq:22.5}
0\longrightarrow K_\bullet\longrightarrow C^+_\bullet
\longrightarrow C_\bullet\longrightarrow0 .
\end{equation}
If $Q$ is one-dimensional, each $K_S$ is either zero or all of $Q^*$. When $K_S\ne0$, the kernels on all nonempty subfaces are also nonzero. Thus the vertices and edges with nonzero kernels form a graph, and $H_0(K_\bullet)$ has one copy of $Q^*$ for each connected component. We have not augmented the complex, so we do not subtract one from the number of connected components.

We must test the class of interest in $C^+_\bullet$ itself. If the kernel coefficient space on an edge is zero, this only means that it cannot be used on its own to make an adjustment in the kernel. If the boundaries of several edge terms cancel after restriction to the old complex, the total boundary of the new edge terms lies in $K_0$.

Take a one-cycle $u\in C_1$ in the old system. Choose a lift $\hat u\in C_1^+$ edge by edge. Since $\partial_{\rm s}u=0$, the boundary $\partial_{\rm s}\hat u$ lies in $K_0$, so we can define
\[
\partial_{\rm con}:H_1(C_\bullet)\longrightarrow H_0(K_\bullet),
\qquad [u]\longmapsto[\partial_{\rm s}\hat u].
\]
Two lifts differ by a chain in the kernel complex, whose boundary represents zero in $H_0(K_\bullet)$. If we add an old boundary to $u$, we can lift the corresponding two-chain and add its boundary to $\hat u$ without changing the resulting class. This proves that the map is well defined.

To check exactness directly, suppose the class of $v\in K_0$ is zero in $H_0(C^+_\bullet)$. Write $v=\partial_{\rm s}y$ with $y\in C^+_1$. Restricting $y$ to the old system gives a cycle that the connecting homomorphism sends to $[v]$. Conversely, by construction every class in the image of the connecting homomorphism becomes a boundary in the new system. Hence
\begin{equation}\label{eq:22.6}
\frac{H_0(K_\bullet)}{\operatorname{im}\partial_{\rm con}}
\ \simeq\
\frac{K_0}{K_0\cap\partial_{\rm s}C_1^+}
\ \lhook\joinrel\longrightarrow H_0(C^+_\bullet).
\end{equation}
The denominator of the middle quotient already contains $\partial_{\rm s}K_1$. If the class of a zero-chain in the new system restricts to zero in the old system, lift the one-chain whose boundary is its restriction. Subtracting the boundary of the lift from the new zero-chain leaves a chain in $K_0$. Thus the image in \eqref{eq:22.6} consists precisely of the classes that vanish upon restriction to the old system.

Even when $Q$ is one-dimensional, lifting an old cycle can make coefficients on distinct components cancel, so the connected components of the graph of nonzero kernel vertices and edges alone do not determine this quotient.

Use the old solution $p$ to form the zero-chain $v=(v_i)_{i\in B}$ in $C_0^+$, with $v_i=\sum_F p_i(F)w_F^+\in W_i(H^+)$ since $p_i(F)=0$ at disallowed positions. Since $p$ annihilates $H$, each $v_i$ lies in $K_i$. Evaluation at $[g]\in Q$ gives exactly $\langle g,p_i\rangle$. Thus $v=r_B(p)$, and $v$ represents $\omega_B(H^+)$ in the new system, since Section~\ref{s:21.1} allows us to replace the initial allocation by any allocation with the required support and row sums.

\begin{proposition}\label{res0-22.3}
In $\bigoplus_{i\in B}Q^*$, we have
\begin{equation}\label{eq:22.7}
r_B(R_B(H))=K_0\cap\partial_{\rm s}C_1^+ .
\end{equation}
\end{proposition}

\begin{proof}
For $z\in R_B(H)$ choose $s(F)\in A_F$ in each row. Since $\sum_i z_i(F)=0$, the transfers of Section~\ref{s:20.13} give
$$
r_B(z)=\sum_F\sum_{i\in A_F\setminus\{s(F)\}}
z_i(F)\bigl([i]-[s(F)]\bigr)w_F^+ .
$$
Each summand is a boundary in $C_\bullet^+$. The sum lies in $K_0$ since $z_i\in H^\perp$ for every $i$.

Conversely, let $v=\partial_{\rm s}y\in K_0$. By \eqref{eq:21.3} write
$$
y_{ij}=\sum_{F:\,i,j\in A_F}u_{ij,F}w_F^+\qquad(i<j)
$$
and take all other coefficients to be zero. Define
$$
z_i(F)=\sum_{\substack{j\in B\\j<i}}u_{ji,F}
       -\sum_{\substack{j\in B\\i<j}}u_{ij,F}.
$$
These entries vanish for $i\notin A_F$ and sum to zero in each row. Comparing the coefficients at $i$ gives
$$
\langle g,z_i\rangle=\sum_F z_i(F)w_F^+(g)=v_i(g)\qquad(g\in H^+).
$$
For $g\in H$ this vanishes since $v\in K_0$. Thus $z\in R_B(H)$, and the same equality on $H^+$ gives $r_B(z)=v$.
\end{proof}

Strictly speaking, the numerator in \eqref{eq:22.2} is $\ker\varepsilon_Q$, whereas the numerator of the middle quotient in \eqref{eq:22.6} is $K_0$. They need not be equal. A representative of the relative obstruction lies in their intersection, and \eqref{eq:22.7} gives the same denominator for both quotients. Thus we can first take the class in the quotient of the intersection and then map it to the two quotients by the natural inclusions. Its image under \eqref{eq:22.6} is the image of the new absolute obstruction $\omega_B(H^+)$ under the natural inclusion of reduced into nonaugmented degree-zero homology.

\begin{example}[Extension to a two-dimensional relation space]

As in Section~\ref{s:20.13}, take $\Delta_{4,2}$, with the rows ordered by the omitted edges $12,13,14,23,24,34$. This time, over $k=\mathbf F_7$, take
\[
h=(1,1,6,2,5,6),\qquad g=(1,0,4,3,3,3),
\qquad H=kh,\quad H^+=\langle h,g\rangle .
\]
First prove independently that $H^+$ is feasible, so that if an old allocation later produces a nonzero vector, we know it can be eliminated. For each actual facet $F=D\setminus e$, take the monic polynomial $q_F(X)=\prod_{a\in F}(X-a)$. In the row order above, the matrix with columns given by the constant vector, the sum of the two roots, and the product of the two roots is
\[
\begin{pmatrix}
1&0&5\\1&6&1\\1&5&6\\1&5&4\\1&4&3\\1&3&2
\end{pmatrix}.
\]
For example, omitting $12$ leaves $34$, so the sum of the two roots is $7=0$ and their product is $12=5$. Multiplying the matrix on the left by either of $h,g$ gives zero. Thus they annihilate all three polynomial coefficient columns, since the linear coefficient column is the negative of the root-sum column, and hence also the evaluation column $(q_F(i))_F$ for each fixed $i$.

Given a three-element block $B$, set
\begin{equation}\label{eq:22.8}
p_i(F)=\frac{q_F(i)}{\prod_{j\in B\setminus\{i\}}(i-j)}
\quad(i\in B).
\end{equation}
If $i\in F$, the numerator is zero. The columns still annihilate $h,g$. Finally, compare $\sum_{i\in B}p_i(F)\prod_{j\in B\setminus\{i\}}(X-j)$ with $q_F(X)$. Both have degree at most two and agree at three distinct points, so they are equal. Comparing quadratic coefficients gives $\sum_i p_i(F)=1$. This gives a common solution for all blocks.

\end{example}

Focus on $B=B_4=123$. In the old system, each of the three edges $12,13,23$ comes only from the omitted edge with the same label. Their respective weights are $1,1,2$, all nonzero. The three vertex spaces and the three edge spaces in the old system are each one-dimensional, and no row is shared by all three vertices. Thus
\[
u=[1,2]1+[2,3]1-[1,3]1
\]
is a generator of the first homology of the old system. Indeed, for the boundary to vanish, the coefficients of the three edges oriented along the cycle must agree, and there is no two-chain with this cycle as its boundary.

In the new system, read the two coordinates using $h,g$ as a basis. The edge weights are $(1,1),(1,0),(2,3)$, respectively, so restriction to the old system is an isomorphism on each of the three edge spaces. Each vertex is incident to two edges whose weights have different directions, so each vertex space is $k^2$. Thus $K_1=0$, and $K_0$ consists of three copies of the second coordinate space.

Lift the old coefficient $1$ separately on the ordered edges $12,23,13$. The three lifts are $(1,1),(1,5),(1,0)$, respectively, since $3/2=5$. Negating the last term and taking the boundary, we find that the first coordinates cancel and the second coordinates are
\begin{equation}\label{eq:22.9}
(-1,\ 1-5,\ 5)=(6,3,5)\in\mathbf F_7^3.
\end{equation}
Since $K_1=0$, this vector represents a nonzero class in $H_0(K_\bullet)$. That class is also $\partial_{\rm con}[u]$, so it vanishes in the quotient in \eqref{eq:22.6}.

In \eqref{eq:22.8} add the following corrections in columns $1,2,3$:
$$
\begin{array}{c|rrr}
 &1&2&3\\ \hline
12&-1&1&0\\
23&0&-1/2&1/2\\
13&1&0&-1
\end{array}
$$
Each row sums to zero. The old weights $1,2,1$ give zero in every column, while the new weights $1,3,0$ give \eqref{eq:22.9}. Subtracting the corrections recovers the common solution. The three isolated kernel vertices alone miss this boundary in the new complex.

\subsection{Affine projection and allowable directions}\label{s:22.10}

Given only $H$, we seek a direction along which $H$ can be feasibly extended. Return to the marked points for the facets in Section~\ref{s:19.7}. To make the relations among them exactly $H$, first regard the standard basis of $E$, with vectors $e_F$, as affinely independent points, and then quotient by $H$.

First take the hyperplane $A=\{x\in E:\sum_F x_F=1\}$. Its translation space is $E_{\Sigma=0}$. For $H\le E_{\Sigma=0}$, define
\[
A_H=A/H,\qquad T_H=E_{\Sigma=0}/H,\qquad a_F=e_F+H .
\]
$A/H$ denotes the quotient obtained by identifying points whose difference is a vector in $H$. Choosing any $a_F$ as the origin identifies $A_H$ with the translation space $T_H$, so $\dim A_H=f-1-\dim H$.

The points $a_F$ affinely span $A_H$ because every $x\in A$ is a combination $\sum_F x_Fe_F$ whose coefficients sum to one. If $h=(h_F)_{F\in\mathcal F}\in E$ and $\sum_F h_F=0$, then $\sum_F h_Fa_F$ represents a translation vector independent of the choice of origin, and in $T_H$ it is precisely $h+H$. Thus the space of all affine relations among these points is exactly $H$.

As in Section~\ref{s:19.7}, set
\begin{equation}\label{eq:22.10}
L_i(H)=\operatorname{aff}\{a_F:i\in F\}.
\end{equation}
If $\{i\}\notin\Delta$, the right-hand side is empty. For any face $S$, choose a facet $F\supseteq S$. Then $a_F$ is a common point of the solution sets corresponding to all $i\in S$. Regardless of the choice of $H$, the nerve contains $\Delta$. The only question is which nonfaces become faces upon taking the quotient.

\begin{theorem}\label{res1-22.4}
Let $H\le E_{\Sigma=0}$. Then $H$ is feasible if and only if the nerve of the family of solution sets in \eqref{eq:22.10}, taken in $A_H$, is exactly $\Delta$. If $H\subseteq H^+\subseteq E_{\Sigma=0}$, then $L_i(H^+)$ is the projection of $L_i(H)$ along the subspace $H^+/H\le T_H$.
\end{theorem}

\begin{proof}
For $p\in H^\perp$ the formula $g_p(x+H)=\langle x,p\rangle$ is well defined since $\langle h,p\rangle=0$ for every $h\in H$. Conversely, let $g$ be affine and $p(F)=g(a_F)$. For $x\in A$,
$$
g(x+H)=g\Bigl(\sum_F x_F a_F\Bigr)=\sum_F x_F g(a_F)=\langle x,p\rangle .
$$
Replacing $x$ by $x+h$ gives $\langle h,p\rangle=0$ for $h\in H$. Since $g_p(a_F)=p(F)$, we obtain inverse maps
\[
\operatorname{Aff}(A_H,k)\ \underset{p\mapsto g_p}{\overset{g\mapsto(g(a_F))_F}{\rightleftarrows}}\ H^\perp .
\]
The constant function $1$ corresponds to $\mathbf1$. By \eqref{eq:22.10},
$$
g_p|_{L_i(H)}=0\iff p(F)=0\ \text{whenever }i\in F\iff p\in M_i(H).
$$
Eliminating the affine equations as in Section~\ref{s:19.1} gives
$$
\bigcap_{i\in B}L_i(H)=\varnothing
\iff \mathbf1\in\sum_{i\in B}M_i(H).
$$
Every face already has a common marked point. Checking the minimal nonfaces now gives the criterion by \eqref{eq:22.1}.

The projection $\pi(x+H)=x+H^+$ sends each $a_F$ to $e_F+H^+$. Affine combinations lift with the same coefficients, so
$$
\pi(L_i(H))=\operatorname{aff}\{e_F+H^+:i\in F\}=L_i(H^+).
$$
This includes the empty affine hull.
\end{proof}

In particular, if $H$ is feasible, distinct facets must have distinct marked points. If we are also given a minimal affine representation as in Section~\ref{s:19.1}, first shrink each solution set to the affine hull of its chosen marked points. Together the points must affinely span the ambient space, since otherwise that space could be made smaller. The affine map on $A$ given by $x\mapsto\sum_F x_Fp_F$, where $p_F$ is the marked point for $F$, has a linear part on $E_{\Sigma=0}$ whose kernel is the relation space $H$ of this form.

From now on assume that $\Delta$ is a flag complex, so every singleton is a face. Given a feasible $H$, write $T=T_H$. Each $L_i(H)$ is nonempty and can be written as $y_i+T_i$, where $y_i$ is a point in it and $T_i$ is its direction space. Changing the base point does not change the direction space, which is spanned by all differences of points in the same solution set.

Take a nonedge $\{i,j\}$, that is, a two-element minimal nonface. Set
\begin{equation}\label{eq:22.11}
U_{ij}=T_i+T_j,\qquad
V_{ij}=U_{ij}+k(y_i-y_j).
\end{equation}
The two solution sets are disjoint, so $y_i-y_j\notin U_{ij}$. Indeed, if $y_i-y_j=t_j-t_i$ with $t_i\in T_i$ and $t_j\in T_j$, then $y_i+t_i=y_j+t_j$ would be a common point. Thus $U_{ij}$ has codimension one in $V_{ij}$. Changing the base points only adds a vector to $y_i-y_j$ from $U_{ij}$, leaving both spaces unchanged.

After projection along $kv$, the two solution sets intersect if and only if there is a point from each whose difference lies in $kv$. Expanding the expressions for the two points gives
\[
y_i-y_j\in U_{ij}+kv .
\]
Write $a=y_i-y_j\notin U_{ij}$. For $u\in U_{ij}$ and $c\ne0$,
$$
a=u+cv\iff v=-c^{-1}u+c^{-1}a.
$$
The coefficient of $v$ in any such expression for $a$ must be nonzero. Conversely, $v\in V_{ij}\setminus U_{ij}$ has a nonzero coefficient of $a$. Thus the projected sets meet precisely for $v\in V_{ij}\setminus U_{ij}$.

Thus a nonzero $v$ gives an allowable projection direction if and only if
\begin{equation}\label{eq:22.12}
v\in V_{ij}\ \Longrightarrow\ v\in U_{ij}
\qquad\text{for every nonedge }\{i,j\}.
\end{equation}
This uses the flag condition. For a general complex, even if the solution sets corresponding to each original nonedge remain disjoint, three solution sets that originally intersected pairwise but had no common point may acquire a common point in the quotient.

\begin{example}[Parallel projection]

Take three pairwise disjoint affine lines in $k^3$, where $k$ has at least three elements. Let $\mathbf u=(1,1,1)$, choose three distinct scalars $c_1,c_2,c_3$, and set
\[
L_1=c_1\mathbf u+ke_1,\qquad
L_2=c_2\mathbf u+ke_2,\qquad
L_3=c_3\mathbf u+ke_3 .
\]
For example, $L_1,L_2$ have constant third coordinates $c_1,c_2$, respectively, so they are disjoint. The sum of their direction spaces is the plane defined by $v_3=0$, and adjoining the difference of the base points gives all of $k^3$. Thus $V_{12}=k^3$, and \eqref{eq:22.12} forces $v_3=0$. The other two pairs, $L_2,L_3$ and $L_1,L_3$, force $v_1=0$ and $v_2=0$, respectively. No nonzero direction keeps all three pairs disjoint.

With only three isolated vertices, this does not show that there is a relation space that cannot be enlarged. Each line need only witness one facet, so it can first be shrunk to a point. Theorem~\ref{res1-22.4} uses the affine hulls of the marked points, so we must check that these hulls are indeed the three lines we want to project.

To do this, choose two distinct points on each line, make each a singleton solution set, and retain the original lines as solution sets. The nerve has three connected components, each consisting of a center and two leaves. The facets are precisely the six edges joining centers to leaves, and the marked point of each edge is the point at its leaf. The two marked points associated with each center affinely span the original line, and the differences among the six points include three independent directions, so the six points affinely span $k^3$.

It now follows from \eqref{eq:22.12} that the corresponding $H$ cannot be enlarged further.

\end{example}

\subsection{Stable subspaces and finite-field exceptions}\label{s:22.14}

A feasible subspace $H$ is maximal if no feasible subspace strictly contains it. Feasibility is downward closed, so if a strict extension exists, a one-step extension exists. By Theorem~\ref{res1-22.4} and equation \eqref{eq:22.12}, for a flag complex it suffices to determine whether an admissible direction exists.

First perform the following calculation in the translation space $T$. Set $T^{(0)}=T$ and define recursively
\begin{equation}\label{eq:22.13}
T^{(a+1)}=T^{(a)}\cap
\bigcap_{\substack{\{i,j\}\in\mathcal B_\Delta\\ T^{(a)}\subseteq V_{ij}}}
U_{ij}.
\end{equation}
If no nonedge satisfies the condition, this step leaves the space unchanged. Indeed, if the candidate vector is already known to lie in $T^{(a)}$ and this entire space lies in $V_{ij}$, then equation \eqref{eq:22.12} requires the candidate vector to lie in $U_{ij}$. If instead only some of the vectors in the current space lie in $V_{ij}$, we cannot require all of them to lie in $U_{ij}$.

Each strict decrease lowers the dimension by at least one. If two successive terms are equal, the same conditions are triggered at the next step, and the space does not change thereafter. Thus after at most $\dim T$ strict decreases we obtain a stable subspace, denoted by $T^{(\infty)}$. By induction, it contains every admissible direction. In particular, if the result is zero, then $H$ is maximal.

For example, the three pairs of centers considered above all satisfy $V_{ij}=T$, so the first step intersects the space with all three coordinate planes and already gives zero. In general, after the first reduction, an inclusion that did not hold before may now hold, so the inclusions must be checked again in the reduced space.

\begin{theorem}\label{res1-22.5}
Let $k$ be an infinite field, $\Delta$ a flag complex and $H\le E_{\Sigma=0}$ a feasible subspace. The stable subspace in equation \eqref{eq:22.13} is the linear span of all nonzero vectors satisfying equation \eqref{eq:22.12}. In particular, $H$ is maximal if and only if $T^{(\infty)}=0$.
\end{theorem}

\begin{proof}
Let $T'=T^{(\infty)}$. Every admissible vector lies in $T'$ by the induction above. Suppose $T'\ne0$. For each nonedge with $T'\subseteq V_{ij}$, stability gives $T'\subseteq U_{ij}$. By \eqref{eq:22.12} every vector in
$$
T'\setminus\left(\{0\}\cup
\bigcup_{\substack{\{i,j\}\in\mathcal B_\Delta\\ T'\not\subseteq V_{ij}}}
(T'\cap V_{ij})\right)
$$
is admissible.

Let $S$ be any proper subspace of $T'$. Adjoin $S$ to the finite family of excluded proper subspaces. For each member $P$ choose $0\ne\lambda_P\in(T')^*$ vanishing on $P$. The product $\prod_P\lambda_P$ is a nonzero polynomial. Since $k$ is infinite, Section~\ref{s:20.8} gives $v\in T'$ with
$$
\prod_P\lambda_P(v)\ne0 .
$$
Thus $v$ is admissible and $v\notin S$. The admissible vectors span $T'$, so $H$ is maximal exactly when $T'=0$.
\end{proof}

The theorem describes the span. We cannot project along an arbitrary nonzero vector in $T'$. For example, represent three isolated vertices by three noncollinear points in an affine plane. For each pair, $U_{ij}=0$, and each $V_{ij}$ is a line. The initial translation space $T$ is not contained in any of these lines, so the stable subspace is still all of $T$. But projecting along the difference of any two points makes those points coincide.

Again take three noncollinear points, now choosing in $\mathbf F_2^2$ the points $0,e_1,e_2$. The stable subspace is still the whole plane. But each of the three nonzero vectors $e_1,e_2,e_1+e_2$ is the difference of some pair of points, so no direction is admissible for projection. By Section~\ref{s:19.12}, the minimum affine dimension of three isolated vertices over the two-element field is exactly two.

In general, suppose $k=\mathbf F_Q$, the stable subspace has dimension $m>0$, and $s$ nonedges satisfy $T^{(\infty)}\not\subseteq V_{ij}$. For each of these $s$ nonedges $\{i,j\}$, the intersection $T^{(\infty)}\cap V_{ij}$ has at most $Q^{m-1}$ elements. If $0<s<Q$, their union has at most $sQ^{m-1}<Q^m$ elements and contains zero, so there is a nonzero vector outside the union. If $s=0$, every nonzero vector in $T^{(\infty)}$ passes the test.

When this count is inconclusive, we can still enumerate the lines in the stable subspace. Choose a basis to give the vectors coordinates, and normalize the first nonzero coordinate to one. Each line appears exactly once, and the total number is
\[
1+Q+\cdots+Q^{m-1}=\frac{Q^m-1}{Q-1}.
\]
It suffices to test each line using equation \eqref{eq:22.12}. Checking only whether the lines are covered by the union of the $V_{ij}$ is not enough, because a direction lying in $U_{ij}$ still passes the test for that pair. For the three isolated points, $U_{ij}=0$ for every pair, so if the $V_{ij}$ cover the stable subspace, all nonzero directions are ruled out.

Over a finite field, there are therefore two ways for the extension process to stop: either the stable subspace is zero, or it is nonzero but contains no admissible direction.

Represent six isolated vertices by the following points in $\mathbf F_2^4$:
\[
0,\ e_1,\ e_2,\ e_3,\ e_4,\ \mathbf u=(1,1,1,1).
\]
These points affinely span the entire four-dimensional space, and each solution set is a single point. Over the two-element field, the difference of two points is their sum. Classifying the differences by the number of nonzero coordinates, the origin paired with the four basis vectors gives four vectors of weight one, sums of pairs of basis vectors give six vectors of weight two, $\mathbf u$ paired with the basis vectors gives four vectors of weight three, and $\mathbf u$ paired with the origin gives the unique vector of weight four.

There are $4+6+4+1=15$ distinct differences in all, precisely the nonzero vectors of the four-dimensional space over the two-element field. Projecting along any nonzero direction identifies some pair of points, making the corresponding vertices span an edge. Thus this representation admits no one-step projection.

The relation space $H$ of the six points has dimension $6-1-4=1$. The six points sum to zero, and six ones sum to zero over the two-element field, so $H$ is the line spanned by the all-ones vector. It is maximal by Theorem~\ref{res1-22.4}. On the other hand, any six distinct points in $\mathbf F_2^3$ give the same nerve, whereas a two-dimensional space has only four points. Therefore
\[
\mu_{\mathbf F_2}(\Delta_{6,1})=4,\qquad
\max_{K\ \text{feasible}}\dim K=6-4=2 .
\]
Here the one-dimensional subspace $H$ cannot be extended, yet there are other feasible subspaces of dimension two. A feasible subspace that attains the largest dimension among all feasible subspaces is called a maximum feasible subspace. Every maximum feasible subspace is maximal, but the six-point example disproves the converse.

For a feasible subspace $K$ of larger dimension, the gain in dimension is $\dim K-\dim H$. The number of independent relations in $H$ lost in passing to $K$ is $\dim H-\dim(H\cap K)$.



\begin{thebibliography}{99}
\raggedright
\bibitem{GII} F.~Cai, \emph{Reconstruction of Equivariant Arrangements and Higher Lifting Obstructions},
\href{https://hexagonmath.org/2612.11449v1}{Hexagon:2612.11449v1} (2026).

\bibitem{GIII} F.~Cai, \emph{Localization, Deletion and Derived Classification of Subspace Arrangements},
\href{https://hexagonmath.org/2612.11496v1}{Hexagon:2612.11496v1} (2026).

\bibitem{FMS} C.~A. Francisco, J.~Mermin and J.~Schweig,
\href{https://math.okstate.edu/people/mermin/papers/A_survey_of_Stanley-Reisner_theory.pdf}{A survey of Stanley--Reisner theory},
in \emph{Connections Between Algebra, Combinatorics, and Geometry},
Springer Proc. Math. Stat., vol.~76, Springer, 2014, pp.~209--234.
\href{https://doi.org/10.1007/978-1-4939-0626-0_5}{doi:10.1007/978-1-4939-0626-0\_5}.

\bibitem{Gal} A.~G\'al,
\href{https://web.vu.lt/mif/s.jukna/boolean/Gal-span-programs.pdf}{A characterization of span program size and improved lower bounds for monotone span programs},
in \emph{Proceedings of the Thirtieth Annual ACM Symposium on Theory of Computing},
ACM, 1998, pp.~429--437.
\href{https://doi.org/10.1145/276698.276855}{doi:10.1145/276698.276855}.

\bibitem{Hochster} M.~Hochster,
\href{https://sites.lsa.umich.edu/hochster/wp-content/uploads/sites/1337/2026/03/Cohen-Macaulay-Rings-Combinatorics-and-Simplicial-Complexes.pdf}{Cohen--Macaulay rings, combinatorics, and simplicial complexes},
in \emph{Ring Theory II}, Lecture Notes in Pure and Appl. Math., vol.~26,
Marcel Dekker, New York, 1977, pp.~171--223.
\end{thebibliography}
\end{document}